%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Xuyang Peng},pdftitle={Denominator gaps in Egyptian fractions: a finite reduction for Erdős Problem \#287}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\vN}{{v_N}}
\newcommand{\vx}{{v_x}}
\allowdisplaybreaks[1]
\title{Denominator gaps in Egyptian fractions: a finite reduction for Erd\H{o}s Problem \#287}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Erd\H{o}s asked whether every representation of one as a sum of distinct
unit fractions with denominators greater than one has two successive
denominators differing by at least three. We give an explicit upper bound
on the largest denominator of any counterexample, reducing the
problem to a finite search. The proof uses 26 groups of linear forms,
the Kim--Sarnak spectral gap and
a distribution estimate for primes at main level \(x^{27/50}\) with
root classes at auxiliary moduli up to \(x^{1/1600}\). We also prove in
Lean 4 that the required gap occurs whenever the largest denominator is at least
\(2^{2^{4096k^{10}}}\), where \(k=145\cdot2^{400\,000\,000\,000}\).
\end{abstract}

\section{The denominator gap problem}
Let \(1<n_1<\cdots<n_r\) be integers with \(\sum_i 1/n_i=1\).
Erd\H{o}s Problem \#287 asks whether \(\max_{i<r}(n_{i+1}-n_i)\ge3\)
\cite{EP}. The example \(1=1/2+1/3+1/6\) attains three.
Erd\H{o}s's theorem on reciprocals in arithmetic progression
\cite{Er32} excludes, in particular, the case of consecutive denominators.
Write \(M=n_r\) for the largest denominator.

\begin{theorem}[26 groups]\label{thm:main}
Put \(k_{26}=26\cdot2^{16\,000\,000}\) and
\[
                         M_{26}=2^{\,2^{1024k_{26}^8}} .
\]
For every \(r\ge2\) and every representation as above with
\(n_r\ge M_{26}\), there is an \(i<r\) for which \(n_{i+1}-n_i\ge3\).
\end{theorem}

\begin{theorem}[145 groups, formalized in Lean 4]\label{thm:classical}
Put \(k_{145}=145\cdot2^{400\,000\,000\,000}\) and
\[
                    M_{145}=2^{\,2^{4096k_{145}^{10}}}.
\]
Every representation as above with \(n_r\ge M_{145}\) has two
successive denominators differing by at least three.
\end{theorem}

Theorem~\ref{thm:classical} has an independent proof using Selberg's
\(\lambda_1\ge3/16\). This choice avoids formalizing the automorphy of
the symmetric fourth power used in the Kim--Sarnak bound
\cite[Appendix 2]{KS}. The Lean 4 theorem
\texttt{Erdos287.erdos\_287\_large} proves the stated implication for
every strictly increasing finite sequence with reciprocal sum one.
The formalization is at \url{https://github.com/Galuisss/erdos-287-lean}.

\begin{corollary}\label{cor:decide}
Erd\H{o}s Problem \#287 reduces to a finite decision procedure.
\end{corollary}
\begin{proof}
For \(3\le M<M_{26}\), start at \(M\) and recursively subtract one or
two while the next denominator is at least two. Check every prefix of
length at least two. With \(L_M=\operatorname{lcm}(1,\ldots,M)\), the
test is the integer equality \(\sum_{n\text{ in prefix}} L_M/n=L_M\).
A match supplies a counterexample. Every possible counterexample occurs
among these prefixes by Theorem~\ref{thm:main}, and both the range
of \(M\) and each tree are finite.
Using Theorem~\ref{thm:classical} gives the same algorithm with
\(M_{145}\) as the upper endpoint.
\end{proof}

The size of \(M_{26}\) is given by
\(\log_2\log_2\log_2 M_{26}=128\,000\,010+8\log_2 26\).
The bound gives a terminating search in principle.

A prime \(p\) comparable in size to \(M\) has only a few multiples up
to \(M\). Reducing a unit fraction identity modulo \(p\) excludes all
these multiples once \(p\) is large compared with their cofactors.
It is enough to exhibit two consecutive integers carrying such primes
between the least and greatest denominators. The observation on the
problem page \cite{EP} is that a prime \(q\) with \((q+1)/2=p\)
also prime gives the adjacent candidates \(q=2p-1\) and \(2p\). Locating a prescribed pair of prime values at
every scale would ask too much of the sieve. Instead we arrange many
forms so that eight occupied groups force a pair at the right distance.
An explicit computation of the within-group second moment then suffices.

The independent sets in our graph of 26 groups have size at most seven.
Accordingly the second-moment ratio must be strictly less than \(26/7\).
The linear upper sieve at level \(N^{b_s}\) contributes \(2/b_s\)
to our bound even before the diagonal and the error allowances are
added. This estimate requires \(b_s>7/13\).
For \(Q=x^\theta\), \(0\le\theta\le1/78\), Zheng's
Theorem~1.1 \cite{Zheng} gives main level \(x^{7/13-3\theta-\varepsilon}\)
with a single integer specifying the residue on every \(q\).
The difficulty is uniformity in the auxiliary root. For one fixed residue
and well-factorable weights, Bombieri, Friedlander and Iwaniec already
reach \(4/7-\varepsilon\) \cite{BFI86}. With triply well-factorable
weights the corresponding exponents are \(3/5\) (Maynard \cite{May}),
\(66/107\) (Lichtman \cite{Licht}) and \(5/8\) (Pascadi \cite{PascDist}),
each with an \(\varepsilon\)-loss. At positive \(\theta\) the root in
our second progression can vary even between the prime divisors of one
auxiliary modulus. Zheng explains the use of the fourfold decomposition
in this range in the remarks following his main theorems.

The choice of 26 also reflects the width of the denominator interval.
For \(G\) equally spaced groups, join \(g,g'\) when their cyclic distance
\(\min(|g-g'|,G-|g-g'|)\) is at least \(d\), where \(2d\le G\).
If \(3d-2\le G\), the graph's
independence number is \(d\): rotate a chosen vertex to zero and take
the other representatives in \([-(d-1),d-1]\). Their span must be at
most \(d-1\); \(d\) consecutive vertices attain the bound. To place
the adjacent pair for every good edge inside \([M/e+1,M]\) with slack,
the extreme distances must satisfy \((G-d)/d<e\).
The linear-sieve moment bound thus needs \(2/b_s<G/d<1+e\).
The ratios \(26/7\) and \(145/39\) meet both requirements. Passing to
145 groups lowers the necessary sieve level from \(7/13\) to \(78/145\).
The classical proof can therefore work at main level \(x^{0.5384}\);
its larger sieve dimension controls the diagonal cost of using 145 groups.

For the 26-group construction Theorem~\ref{thm:roots} has main level
\(x^{27/50}\) throughout \(0\le\theta\le1/1600\), with a separately
weighted choice of root at each auxiliary modulus. The gain in Type I
comes from two changes of level in the exceptional spectrum. Type II
uses the fixed-level Kim--Sarnak bound and retains compatibility of
the two labels when applying Cauchy's inequality. Both proofs use the
zero-free half-plane \(\Re s>7/8\) in \eqref{eq:zf} to obtain explicit
error bounds for the individual prime moment, the small-modulus estimate
and character sums over rough numbers. The Lean proof obtains this
half-plane from the Dirichlet \(L\)-function theorem of Alp\"oge and
Claude \cite{Alpoge}. A direct analytic proof is given in
\cite[Theorem 1.1]{QRH}. Section~\ref{sec:threshold} identifies the
logarithmic saving that would suffice for finiteness without a numerical bound.
Sections~\ref{sec:geometry}--\ref{sec:sieve} give the common construction,
occupancy criterion and sieve. Sections~\ref{sec:dispersion}
and~\ref{sec:threshold} prove Theorem~\ref{thm:main}.
Section~\ref{sec:classical} proves Theorem~\ref{thm:classical} by
applying the classical Kloosterman estimate to the same two complete sums.
We write \(\vN=\log N\) at the sieve scale and \(\vx=\log x\) at a
prime-counting endpoint. All logarithms are natural unless a base is indicated.

\begin{table}[htbp]
\centering
\caption{Notation for the sieve and the dispersion estimates}
\begin{tabular}{@{}ll@{}}
\toprule
Symbols & Use in the proof\\
\midrule
\(m,M;\ a_i,A_i,D,S\) & endpoint denominators; template points, slopes, lcm and spacing\\
\(N,X;\ \mathcal F,I,J,L\) & sieve scale and interval length; kernel and its three integrals\\
\(F,\mathcal P;\ q,t=rs\) & fixed modulus and polynomial; auxiliary and main moduli\\
\(b,b_s,\delta\) & main distribution exponent, sieve exponent and kernel support bound\\
\(\tau(n);\ \tau_G,c_G\) & divisor function; exponent margin and slope of the block split\\
\(M_b,V;\ R,S';\ K\) & bilinear lengths; modulus-factor lengths; \(K=V/S'\)\\
\(\mathfrak a,\mathfrak b\) & factors \(x^{10^{-18}},x^{10^{-23}}\) for explicit losses\\
\(J_q;\ P,T\) & product \(q_1q_2\) in Type II; dyadic spectral index lengths\\
\(L_{\rm sp},P_0\) & spectral level and natural length after Poisson summation\\
\bottomrule
\end{tabular}
\end{table}

\input{geometry}
\input{moments}
\input{sieve}
\input{dispersion}
\input{type-ii}
\input{threshold}
\input{classical}
\appendix
\input{spectral}
\input{exponents}
\input{interval-spectrum}

\end{document}

%% file: geometry.tex
\section{Two consecutive excluded denominators}\label{sec:geometry}

Write \(m=n_1\). Comparison of the decreasing function \(1/t\) with
its integral gives
\[
 1\le\sum_{m\le j\le M}\frac1j\le\log\frac M{m-1},
 \qquad m\le M/e+1.
\]
We call a positive integer \emph{excluded at \(M\)} if it is absent from
every unit fraction representation of one with all denominators at most \(M\).

\begin{lemma}\label{lem:exclusion}
Let \(p\le M\) be prime. Put \(K=\lfloor M/p\rfloor\),
\(L_K=\operatorname{lcm}(1,\ldots,K)\) and \(B_K=\sum_{j\le K}L_K/j\).
If \(p>B_K\), every multiple of \(p\) is excluded at \(M\).
\end{lemma}
\begin{proof}
We have \(B_K\ge K\), so \(p\nmid L_K\).
Multiply the identity by \(pL_K\) in the local ring \(\mathbb Z_{(p)}\)
and reduce modulo \(p\). If \(J=\{j:pj\text{ occurs}\}\), the residue
is \(\sum_{j\in J}L_K/j=0\bmod p\). A nonempty \(J\) gives an integer
in \([1,B_K]\).
\end{proof}

If two consecutive integers in \([M/e+1,M]\) are excluded, any representation
ending at \(M\) has a gap of at least three. The following template
produces such integers from prime values of two linear forms.
In Sections~\ref{sec:geometry}--\ref{sec:sieve} choose
\((G,d_0)=(26,7)\) or \((145,39)\), and write \(k=k_G\).

\begin{lemma}\label{lem:template}
Partition the indices \(1,\ldots,k\) consecutively into \(G\) groups
of size \(k/G\), numbered \(0,\ldots,G-1\). There exist positive integers
\(a_1<\cdots<a_k\) and \(S\ge1\) with the following properties.
\begin{enumerate}
\item[(i)] For every \(i<j\), \(d=a_j-a_i\) divides both \(a_i\) and \(a_j\).
\item[(ii)] If \(i,j\) lie in groups \(g<g'\), then
\(|d/S-(g'-g)|<10^{-4}\).
\item[(iii)] For \(H=a_k\) and \(D=\operatorname{lcm}_i a_i\),
\(\log_2H<1+3k^8\) and \(\log_2D<k^{10}\).
\end{enumerate}
\end{lemma}
\begin{proof}
Set \(T_0=10^6k\), \(V_0=GT_0\), \(P_{*}=16k^4\),
\(R=P_{*}!\), \(C=R^{k+1}\), and put
\[
 S_0=10^7 k^4 C^2(V_0+1),\qquad S=S_0T_0,\qquad U_0=S_0(V_0+1).
\]
Take the targets \(v_i=T_0g+j\) for \(0\le j<k/G\) in their increasing
order, starting with \(i=1\). Independently and uniformly choose \(h_i\)
in \([S_0v_i,S_0v_i+S_0/100]\) congruent to \(R^i\bmod C\).
The \(L_i\ge S_0/(200C)\) choices for \(h_i\) are consecutive terms
of a progression of step \(C\). For \(p>P_{*}\) this step is a unit modulo
\(p\), so at most \(\lceil L_i/p\rceil\) choices lie in any given
class. Its probability is at most \(1/p+1/L_i\le1/p+200C/S_0\).
For two distinct edges the probability that their
differences are both zero modulo \(p\) is at most the square of this
bound. For incident edges, condition on their common vertex. Since
every difference is at most \(U_0\), the probability of any collision
is bounded by
\[
 \frac{k^4}{8}
 \left(\frac{2}{P_{*}}+\frac{80000C^2(V_0+1)}{S_0}\right)<1 .
\]
Here we used \(\sum_{n>P_{*}}n^{-2}\le1/P_{*}\).
Choose a tuple avoiding all collisions, for example the lexicographically
first one. Let \(L_{\Delta}\) be the least common multiple of its differences.
For \(p\le P_{*}\) we have \(v_p(h_i)=i v_p(R)\), so the \(p\)-part of
each difference divides both endpoints. Choose \(u\equiv0\bmod p^{v_p(L_{\Delta})}\)
at these primes. A prime \(p>P_{*}\) dividing \(L_{\Delta}\) occurs on a unique edge
\(ij\). Choose \(u\equiv-h_i\bmod p^{v_p(L_{\Delta})}\) there. The Chinese
remainder theorem gives \(1\le u\le L_{\Delta}\). Set \(a_i=u+h_i\).
The normalized distance error is at most \((k/G+1)/T_0\).
Finally \(\log_2 R\le P_{*}\log_2 P_{*}<k^5\) and \(\log_2 U_0<6k^6\).
Thus \(H\le 2U_0^{\binom{k}{2}}\) and \(D\le H^k\), as asserted.
\end{proof}

Use the distinct slopes \(A_i=D/a_i\) and forms \(T_i(n)=A_i n+1\).
For every prime \(p\), \(n=0\bmod p\) avoids all their roots.
We say a group is \emph{hit} at \(n\) when one of its forms is prime.
Put \(N=SM/D,\ c_-=d_0-0.003,\ c_+=d_0-0.001\) and
\[
  \mathcal I=(c_-N,c_+N],\qquad X=|\mathcal I|_{\mathbb R}=N/500 .
\]
\begin{lemma}\label{lem:eight}
If \(M\ge M_G\) and some \(n\in\mathcal I\) hits more than \(d_0\) groups,
there are two consecutive integers excluded at \(M\) in \([M/e+1,M]\).
\end{lemma}
\begin{proof}
Join two groups at cyclic distance at least \(d_0\), so their ordinary
absolute difference lies in \([d_0,G-d_0]\).
Rotate a vertex of an independent set to zero; all vertices then have
representatives in \([1-d_0,d_0-1]\). Their span is at most \(2d_0-2\le
G-d_0\), so a span of at least \(d_0\) would give an edge. Thus the
independence number is \(d_0\), attained by \(d_0\) consecutive groups.

Choose prime values from two hit groups joined by an edge, and put
\(d=a_j-a_i>0\). The integers
\[
 z=\frac{Dn+a_i}{d}=\frac{a_i}{d}T_i(n),\qquad
 z+1=\frac{Dn+a_j}{d}=\frac{a_j}{d}T_j(n)
\]
satisfy
\[
 z\ge\frac{c_- M}{G-d_0+0.0001}>(1/e+10^{-5})M,\qquad
 z+1\le\frac{c_+M+H/S}{d_0-0.0001}\le M .
\]
For the strict inequality both \(6.997/19.0001\) and \(38.997/106.0001\)
exceed \(40320/109601+10^{-5}\), and \(e>109601/40320\).
For the last inequality use \(H/S<0.0009M\), by
Lemma~\ref{lem:template} and the formula for \(M_G\). Both primes exceed \(c_-SM/H\).
Put \(K_0=\lceil H/(c_-S)\rceil\). Then \(K_0\le H\) and
\(\log_2(K_0B_{K_0})\le (H+2)\log_2 H<2^{4k^8}\).
In particular \(M>K_0B_{K_0}\), each prime exceeds \(B_{K_0}\), and
its cofactor cutoff is at most \(K_0\).
Lemma~\ref{lem:exclusion} applies, since \(B_j\) increases with \(j\).
\end{proof}

%% file: moments.tex
\section{The number of occupied groups}\label{sec:moments}
Let \(\omega\) be any nonnegative weight on the integers in \(\mathcal I\).
Write \(Z=\sum_n\omega(n)\), \(P_i=\sum_n\omega(n)1_{\mathbb P}(T_i(n))\)
and \(P_{ij}=\sum_n\omega(n)1_{\mathbb P}(T_i(n))1_{\mathbb P}(T_j(n))\).
Let \(X_g(n)\) count the prime values in group \(g\), and \(Y(n)\)
the number of hit groups. If \(Z>0\), write \(\mathbb E\) for expectation
with respect to \(\omega/Z\). Cauchy's inequality on the product of
the probability space and the set of groups gives
\begin{equation}\label{eq:occupancy}
 \left(\sum_g\mathbb E X_g\right)^2
 \le\mathbb E Y\cdot\sum_g\mathbb E X_g^2 .
\end{equation}
Only pairs in the \emph{same} group enter the denominator on the right.
This allows one to force prime values in different groups without
prescribing which pair of forms takes prime values.

Set \(u=10^{-5},\ \eta=10^{-7},\ C_s=2/b_s+0.0003\).
In Table~\ref{tab:routes}, \(b\) is the main distribution exponent,
and \(\tau_G,c_G\) specify the block split in Section~\ref{sec:dispersion}.
\begin{table}[ht]
\centering
\caption{Sieve parameters for the two constructions}\label{tab:routes}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
\(G\)&\(d_0\)&\(\delta\)&\(b_s\)&\(b\)&\(T_{\min}\)&\(\tau_G\)&\(c_G\)\\
\midrule
26&7&\(1/3200\)&0.5399&\(27/50\)&3100&\(5\cdot10^{-11}\)&\(11/50\)\\
145&39&\(10^{-6}\)&0.53835&0.5384&200000&\(10^{-7}\)&\(52/125\)\\
\bottomrule
\end{tabular}
\end{table}
\begin{proposition}\label{prop:mom}
Suppose there are positive \(\mathcal H,I,J,L\) and \(T>T_{\min}\) with
\begin{align}
 0< Z&\le(1+u)\mathcal H I,&
 P_i&\ge(1-u)\mathcal H J,&
 P_{ij}&\le(C_s+u)\mathcal H L, \label{eq:moments}\\
 kJ/I&\ge(1-\eta)T,& L/I&\le(1+\eta)(T/k)^2 .\label{eq:kernel}
\end{align}
The upper bound on \(P_{ij}\) is needed only for distinct indices in a
common group. Then some \(n\in\mathcal I\) hits more than \(d_0\) groups.
\end{proposition}
\begin{proof}
In \(Z\sum_g\mathbb E X_g^2\) the diagonal
contributes exactly \(\sum_iP_i\). There are \(k(k/G-1)\) ordered off-diagonal
pairs. Hence the ratio \(G\sum_g\mathbb E X_g^2/(\sum_g\mathbb E X_g)^2\)
is at most
\[
 \frac{G(1+u)}{T_{\min}(1-u)(1-\eta)}
 +(C_s+u)\frac{(1+u)(1+\eta)}{(1-u)^2(1-\eta)^2}
 <\begin{cases}3.7133<26/7,&G=26,\\3.7163<145/39,&G=145.\end{cases}
\]
Both comparisons follow by rational arithmetic with Table~\ref{tab:routes}.
It follows from \eqref{eq:occupancy} that \(\mathbb E Y>d_0\).
\end{proof}

\subsection{A kernel with explicit integral bounds}
For a symmetric function \(\mathcal F\) on the positive orthant write
\[
 I=\int \mathcal F^2,\qquad
 J=\int\left(\int \mathcal F\,dt_i\right)^2d\mathbf t_{\ne i},\qquad
 L=\int\left(\iint \mathcal F\,dt_i\,dt_j\right)^2d\mathbf t_{\ne i,j}.
\]
The outer integrations in \(J,L\) are over all remaining coordinates.
We construct \(\mathcal F\) with support in \(\sum_i t_i\le\delta\).
Put \(\ell_k=\log k\), \(h=0.9\delta/(k\ell_k)\) and
\(T=kh\ell_k^2/(1-1/k)\). Take a smooth nonincreasing cutoff
\(\upsilon\) equal to one on \((-\infty,0]\) and zero on \([1,\infty)\).
For quantitative Fourier estimates take \(\upsilon(t)=\Pr(Z_0\ge t)\),
where \(Z_0\) is the sum of \(m_0+1\) independent uniforms on
\([0,1/(2m_0+2)]\) and a smooth random variable supported on
\([1/4,1/2]\), with \(m_0=60k+60\).
By differentiating distinct uniform factors in the convolution,
\(\|\upsilon^{(j)}\|_\infty\le(4m_0+4)^j\) for \(j\le m_0+1\).
Put \(\xi_0(y)=\upsilon(y)\), \(\xi_j(y)=\upsilon(y-j)-\upsilon(y-j+1)\) for \(j>0\).
Use the finite tensor sum
\begin{equation}\label{eq:F}
 \mathcal F(\mathbf t)=
 \sum_{\substack{0\le j_i<k\\h\sum_i(j_i+1)\le\delta}}
       \prod_i\frac{\xi_{j_i}(t_i/h)}{1+t_i/h}.
\end{equation}

\begin{lemma}\label{lem:kernel}
The integrals of \eqref{eq:F} satisfy \eqref{eq:kernel}, and
\(\min(I,J,L)> k^{-4k}\).
\end{lemma}
\begin{proof}
For the rectangular product with \(0\le y=t/h\le k-1\), the two
one-dimensional integrals are \(h\ell_k\) and \(h(1-1/k)\).
Thus \(I_0=[h(1-1/k)]^k\), \(J_0/I_0=T/k\), \(L_0/I_0=(T/k)^2\).
Expanding the rectangle to \(y\le k\) increases each of the three
integrals by a factor at most \(1+10/k\). The corresponding
one-dimensional ratios are \(\log(k+1)/\ell_k\) and
\(1+1/(k^2-1)\), the first occurring at most four times.

For the lower bounds use independent \(Y_i\) of density
\((1+y)^{-2}/(1-1/k)\) on \([0,k-1]\).
Direct integration gives \(\mathbb EY_i\le\ell_k\) and
\(\mathbb EY_i^2\le k\). For any subset of the coordinates
the sum of the \(hY_i\) has mean at most \(0.9\delta\) and variance
at most \(0.81\delta^2/\ell_k^2\). It exceeds \(0.95\delta\) on a
set of probability at most \(324/\ell_k^2\). On the complement, the
remaining at most two inner integrations in \(J,L\) can use their
full intervals: \(2h(k-1)+2kh<0.05\delta\), including the rounding
to the upper ends of the cells in \eqref{eq:F}. Their partition
functions sum to one there. Each integral is thus between
\(1-324/\ell_k^2\) and \(1+10/k\) times its rectangular value.
Since \(\ell_k>0.69\cdot16\,000\,000\), their ratios give
\eqref{eq:kernel} with the stated \(\eta\). In the two rows
\(T>0.9\delta\log k>T_{\min}\), using \(\log 2>0.69\).
Also \(h(1-1/k)>k^{-2}\) and \(T/k>1/k\), giving the common lower bound.
\end{proof}

%% file: sieve.tex
\section{The prime-pair sieve}\label{sec:sieve}
In this section the common scale bound \eqref{eq:scale} for \(G=26\)
is supplied by \eqref{eq:class-scale} when \(G=145\).
Put \(\vN=\log N\), \(U=2^{2k^6}\), and \(W=\prod_{p\le U\ {\rm or}\ p\mid D}p\).
Every prime dividing a slope or a difference of slopes divides \(D\).
The identity \(a_i a_j(A_i-A_j)=D(a_j-a_i)\) and the divisibility \(a_j-a_i\mid D\) give the assertion.
Thus away from \(W\) all roots of the forms \(T_i\) are distinct and nonzero.
Define
\[
 \mathcal B=\varphi(W)\vN/W,\qquad
 \mathcal H=\frac{X}{W\mathcal B^k}
       \prod_{p\nmid W}\frac{1-k/p}{(1-1/p)^k},
 \qquad E=\frac{N}{10^8 Wk^{4k}\vN^k}.
\]
Since \(\log(1-k/p)-k\log(1-1/p)\ge-k^2/p^2\) for \(p>U\),
the product exceeds \(1/2\). Thus \(E\le u\mathcal H\min(I,J,L)\).

Use the tensor expansion in \eqref{eq:F}, writing \(\mathcal F=\sum_\alpha\prod_i f_{\alpha i}\)
and \(f_{\alpha i}^*(t)=\int_t^\infty f_{\alpha i}(z)\,dz\) for \(t\ge0\).
Our weight is the multidimensional sieve of Maynard \cite{MaySmall}
in the normalization of Banks, Freiberg and Maynard \cite[Section 4]{BFM}:
\[
 \omega(n)=1_{W\mid n}\left[
 \sum_{\substack{d_i\mid T_i(n)\\1\le i\le k}}
 \left(\prod_i\mu(d_i)\right)\sum_\alpha\prod_i
          f^*_{\alpha i}(\log d_i/\vN)\right]^2 .
\]
The product of the divisors in each tuple is at most \(N^\delta\).
The absolute value of the coefficient before its M\"obius factors is at most
\(\int\mathcal F\le[h\log(k+1)]^k<1\).

\subsection{From two primes to three congruences}
Fix \(j\ne l\) and set \(p=T_j(n)\). When both forms are prime the
divisors at \(j,l\) equal one in both copies of the weight, since the
forms exceed \(N\). Keep them equal to one throughout this upper bound
and call the resulting weight \(\omega_{jl}\). Put \(y=\exp(\vN^{1/3})\),
\(z=N^{1/4}\). Use the small-prime weight of \cite[Section 6]{Mer} on \(T_l\),
\[
 \rho(t)=\left(\sum_{\substack{d\mid t\\ p'\mid d\Rightarrow p'\le y,\ p'\nmid W}}
      \mu(d)\upsilon\bigl(\log d/(\delta^2\vN)-1\bigr)\right)^2 .
\]
Its square expands into coefficients \(\sigma_e\) with \(e\le N^{4\delta^2}\)
and \(|\sigma_e|\le3^{\omega_0(e)}\), where \(\omega_0\) counts distinct
prime factors. On a prime exceeding \(z\) its value is one. Majorize
the remaining prime indicator by a nonnegative upper sieve on \(y<p'<z\)
and use \(\Lambda(p)/\vN\) for \(1_{\mathbb P}(p)\).

For a sieve divisor \(d\) in the last interval let \(t=de\).
The height bound in Lemma~\ref{lem:template} and the common scale bound
give \(\log y=\vN^{1/3}>\max(\log U,\log D)\). Thus every prime
of \(d\) exceeds every prime of \(W\), and the support of \(\sigma_e\)
already imposes \((e,W)=1\). In particular \((t,F_jA_l)=1\).
The remaining \(k-2\) coordinates specify a squarefree modulus
\(q=\prod_{i\ne j,l}[d_i,d_i']\le N^{2\delta}\).
Nonzero terms have \((q,t)=1\) by distinctness of the roots.
In the variable \(p\) the congruences are precisely
\begin{equation}\label{eq:classes}
 p\equiv1\pmod{F_j},\qquad p\equiv a\pmod t,\qquad p\equiv b_q\pmod q,
 \quad F_j=A_jW,\quad a=1-A_j/A_l .
\end{equation}
Here \(b_q\) is a unit root modulo \(q\) of
\(\mathcal P_{jl}(p)=\prod_{i\ne j,l}(A_i p+A_j-A_i)\).
A rational congruence uses the inverse of its denominator. At each
prime dividing \(q\) the root specifies the unique coordinate and at
most three choices of divisor occurrence. Hence a fixed root has
coefficient at most \(3^{\omega_0(q)}\le\tau(q)^2\).
The coefficient is independent of the sieve divisor \(t\).

\subsection{A signed remainder}
Set \(w=N^{10^{-18}}\), \(D_s=N^{10^{-8}}\), \(D_b=N^{b_s-10^{-7}}\).
Use the Selberg upper square on \(y<p'<w\), of level \(D_s\), and the
upper Rosser weight of level \(D_b\) on \(w\le p'<z\).
The model density is \(g(p')=1/(p'-1)\), extended multiplicatively
on squarefree integers. Write \(V_1,V_2\) for the products of \(1-g\)
over the two respective ranges. In the small range the Selberg diagonalization
gives the main term \(1/\sum_{r\le\sqrt{D_s}}\prod_{p'\mid r}g(p')/(1-g(p'))\),
where \(r\) is squarefree and supported on the range.
Multiplying the denominator by \(V_1\) gives the probability that a product
of independently selected primes is at most \(\sqrt{D_s}\), each prime
being selected with probability \(g(p')\). Its expected logarithm is
at most \(4\log w\), so the probability is at least \(1-8\cdot10^{-10}\).
The square has coefficients bounded by \(3^{\omega_0(d)}\).

For the large range use \cite[Proposition 13 and Table 1]{BJS}.
The dimension parameter is at most \(10^{-8}\): for \(w\le a'<b'\)
the product of \((1-g(p'))^{-1}\) is at most
\((\log b'/\log a')(1+10/\log^2 a'+10/a')\) by the finite
Mertens bounds \cite[Theorem 7]{RS}. For \(1<a'<w\le b'\), the
sieving primes in \([a',b')\) are exactly those in \([w,b')\), and
\(\log b'/\log w\le\log b'/\log a'\). For \(b'\le w\) the product is one.
The linear sieve parameter is
\(s=4(b_s-10^{-7})\in(2,3)\). Its upper function is
\(2e^\gamma/s\) and the additive error is at most \(106\cdot10^{-8}\).
Combining the two weights yields a majorant with model sum at most
\(V_1 V_2 (2e^\gamma/(4b_s)+2\cdot10^{-6})\).

Let \(\lambda^{\rm pair}\) denote the convolution of the two upper-sieve
coefficient sequences with the small-prime coefficients \(\sigma_e\).
The following form of well-factorability retains the signs in the error.
For the classical well-factorable remainder in the linear sieve see \cite{Iw}.

\begin{lemma}[Factorization of the pair-sieve weight]\label{lem:rosser-split}
Put \(B_0=10^{18}\), \(L_s=N^{b_s+4\delta^2}\), and
\(\mathcal A=(100\vN)^{4B_0}\).
For every split of \(L_s\), the squarefree restriction of
\(\lambda^{\rm pair}/\mathcal A\) has a representation \eqref{eq:split}
with both factors bounded by \(\tau^{B_0+8}\). The same assertion
holds at any larger level.
\end{lemma}
\begin{proof}
On an ordered prime tuple
\(p_1>\cdots>p_j\ge w\), \(j\le B_0\), the upper Rosser support is
\(p_1\cdots p_{i-1}p_i^3<D_b\) for odd \(i\).
For every \(i\), including even \(i\) by the preceding odd condition,
\(p_1\cdots p_{i-1}p_i^2<D_b\).
In a dyadic box meeting this support let \(U_i\) be the upper endpoints.
Then \(\prod_{\nu<i}U_\nu U_i^2\le2^{B_0+2}D_b\le N^{b_s}/D_s\).
For any prescribed pair of capacities of product \(N^{b_s}/D_s\),
assign the \(U_i\) in order to either capacity with sufficient space.
Failure at step \(i\) contradicts the preceding inequality.
The choice depends only on the box and the capacities.

To retain the ordering and the Rosser cutoffs on each box, encode
\(\log p\) by \(\lfloor\lceil N^3\rceil\log p\rfloor\) in
\(\mathbb Z/\lceil N^6\rceil\mathbb Z\).
The strict product cutoff uses the half-integer \(\lceil D_b\rceil-1/2\).
The separation of the adjacent logarithms is at least \(1/(4N)\)
near this cutoff and dominates the rounding errors. The ordering is detected
by positive differences. Each of the at most \(2j\) interval indicators
has Fourier coefficient absolute sum at most \(10\vN\), by the geometric
sum formula. Factoring the resulting phases and summing over all boxes
costs at most \(\sum_{j\le B_0}(2\vN)^j(10\vN)^{2j}\le(100\vN)^{4B_0}\).
If a factor receives \(a\le B_0\) prime slots, a fixed squarefree
product \(r\) has at most \(a!\) assignments to the slots. Each phase has
modulus one and \(a!\le 2^{aB_0}=\tau(r)^{B_0}\) when \(\omega_0(r)=a\).
The small Selberg square and \(\sigma_e\) can be put into the larger
capacity, by removing their levels before the split. Their total level
is \(D_s N^{4\delta^2}\), below the square root of the combined level.
The final level is \(N^{b_s+4\delta^2}<N^b\) in each row of
Table~\ref{tab:routes}, and the factors
are bounded by \(\tau^{B_0+8}\). In detail, write \(L_s=N^{b_s+4\delta^2}\).
For capacities \(R_0S_0=L_s\), divide the larger capacity by
\(D_sN^{4\delta^2}\) and pack the Rosser primes in the resulting two
capacities. Allocate both small weights to the larger factor.
On squarefree \(t\) the number of ways of assigning its primes to
the two small weights and this factor is at most \(3^{\omega_0(t)}\);
their local coefficient bounds are absorbed by the eight extra
divisor powers. Thus the convolution weight of \(t=de\), divided by
\(\mathcal A=(100\vN)^{4B_0}\), satisfies \eqref{eq:split} at \(L_s\).
For a split of \(x^b\ge L_s\), decrease the two capacities to
numbers at least one with product \(L_s\) and use this representation.
All its convolutions then vanish above \(L_s\). The family of
coefficients \(\gamma(q,b)\) computed in \eqref{eq:classes} is the
same for every split.
\end{proof}

\subsection{The Euler factors and the precision required}
The Chinese remainder theorem
gives one residue class for each compatible tuple. For the mass put
\(b_p=p\), and for the prime coordinate put \(b_p=p-1\).
After Mellin separation, at a prime outside \(W\) the factor is
\[
 1-\frac{1}{b_p}\sum_{\text{active }i}
       (p^{-s_i}+p^{-s_i'}-p^{-s_i-s_i'}),\qquad
 s_i=(1+it_i)/\vN,\quad s_i'=(1+it_i')/\vN .
\]
Divide by the product over active coordinates of
\((1-p^{-1-s_i})(1-p^{-1-s_i'})/(1-p^{-1-s_i-s_i'})\).
The terms of order \(1/p\) cancel. The quotient differs from one by at most
\(100k^2/p^2\), by the logarithm series. At zero shifts the full local
corrections for \(k\) unrestricted coordinates and \(k-1\) coordinates
beside one prime agree since
\((1-(k-1)/(p-1))/(1-1/p)^{k-1}=(1-k/p)/(1-1/p)^k\).
The length in the \(T_j\)-variable is \(A_jX\) and
\(\varphi(A_jW)=A_j\varphi(W)\).

To quantify the integral comparison, we use Fourier inversion.
Extend each one-dimensional primitive smoothly to the left by the
same formula on \((-h/2,0)\) times \(\upsilon(-4t/h-1)\), and by zero
farther left. Use the Fourier transform of \(e^t f^*(t)\), as in
\cite[Lemma 4.1]{Poly}. Integrating \(m_0\) times by parts bounds its
density by \(2^{k^3}(1+|t_i|)^{-m_0}\): on the support the inverse
scale is below \(k^3\), and the derivatives through order \(m_0\)
are bounded by \(e^2 2^{4m_0}(m_0+1)!(16(m_0+1)/h)^{m_0}\).
The same bound holds for the auxiliary cutoff in \(\rho\).
There are at most \(k^{2k}\) tensor pairs.
For frequencies at most \(\vN^{1/3}\), the zeta factors contribute
\(s_i s_i'/(s_i+s_i')\) with relative error at most \(100\vN^{-2/3}\)
per coordinate, by \(|\zeta(1+s)-1/s|\le3\) for \(|s|\le1/10\),
\(\Re s>0\). Removing primes in \(W\) costs at most
\(50\vN^{-2/3}\sum_{p\mid W}(\log p)/p\) per coordinate in the logarithm.
This sum is at most \(2\log U+(\log D)/U\).
For the auxiliary coordinate the primes up to \(y\) cost at most
\(100\vN^{-2/3}\log y\). At higher frequencies bound the actual Euler
product by \((1+\vN)^{6k}\) and integrate the decaying density in the
large coordinate. After normalization the loss is at most \(\vN^k(2+\vN)^4\).
Thus the absolute errors in the normalized integrals are bounded by
\[
 2^{k^6}\{U^{-1}+(2+\log U)\vN^{-2/3}+\vN^{-1/3}+\vN^{-1}\}
 <10^{-10}k^{-4k},
\]
using the scale inequality \eqref{eq:scale} below. The model integrals
are precisely \(I,J,L\), by the one-dimensional Fourier inversion for
the primitive and its derivative. For the mass and the prime coordinate
the resulting main terms are \(\mathcal H I,\mathcal H J\).
For the \(\Lambda(T_j)/\vN\) mass with \(\rho(T_l)\omega_{jl}\) the model is
\[
 \mathcal H\mathcal B L\,R_y\prod_{p\le y,\ p\nmid W}(1-1/p).
\]
Here the factor \(1-1/p\) is relative to the singular series already
in \(\mathcal H\). Conditional on the prime coordinate the raw exclusion
density for one other root is \(1/(p-1)\). For \(p\le y,\ p\nmid W\)
the \(k-2\) ordinary coordinates and the auxiliary coordinate together
exclude \(k-1\) distinct unit roots. At zero shifts the normalization is
\[
 \frac{1-(k-1)/(p-1)}{(1-1/p)^{k-2}}
     =\frac{1-k/p}{(1-1/p)^k}(1-1/p).
\]
For \(p>y\) only the \(k-2\) ordinary coordinates are active. Their
zero-shift factor divided by the local factor of \(\mathcal H\) is
\[
 \frac{1-(k-2)/(p-1)}{(1-1/p)^{k-2}}
 \frac{(1-1/p)^k}{1-k/p}
 =1+\frac{k-1}{p(p-k)} .
\]
Their product \(R_y\) satisfies \(\log R_y\le
2(k-1)\sum_{n>y}n^{-2}\le 2k/y\), since \(y>2k\) and
\(\sum_{n>y}n^{-2}\le 1/\lfloor y\rfloor\). Hence \(1\le R_y\le1+4k/y\).
For \(y<p<z\) we have \(1-g(p)\le1-1/p\). Multiplying by \(V_1V_2\)
and applying \cite[Theorem 7]{RS} bounds the combined local product by
\(R_y(W/\varphi(W))e^{-\gamma}(1+1/\log^2 z)/\log z\).
Since \(\log z=\vN/4\), the leading coefficient in the double moment
is \(2/b_s\). The correction \(4k/y<10^{-8}\) and the preceding
main-term errors fit the \(0.0003\) allowance in \(C_s\).

For the mass the total rounding error is at most \(N^{2\delta}(1+\vN)^{2k}\).
For \(P_i\), count \(\Lambda(T_i)\), remove prime powers, then divide
by \(\log(40DN)\) to obtain a lower bound. For the auxiliary mass
retain the powers and divide by \(\vN\).

The Dirichlet \(L\)-function theorem of Alp\"oge and Claude \cite{Alpoge}
gives \(L(s,\chi)\ne0\) for every modulus \(q\ge1\) and every
Dirichlet character \(\chi\bmod q\) when \(\Re s>1/2\) and
\((\chi,s)\ne(\chi_0,1)\), where \(\chi_0\) is the principal character.
Since \(7/8>1/2\), the region needed here is
\begin{equation*}\tag{ZF}\label{eq:zf}
 L(s,\chi)\ne0\qquad(\Re s>7/8,\quad \chi\ne\chi_0\ \text{or}\ s\ne1).
\end{equation*}
A direct analytic proof of this weaker half-plane for all Dirichlet
characters is given in \cite[Theorem 1.1]{QRH}. We deduce the explicit bound
\begin{equation}\label{eq:pnt}
 |\psi(x;q,a)-x/\varphi(q)|\le10^8x^{31/32}\log(200qx)
 \quad ((a,q)=1).
\end{equation}
On the disc of radius \(71/64\) at \(2+it\), remove the
principal pole by using \(f=(s-1)\zeta(s)/(s+1)\), and otherwise take
\(f=L(s,\chi)\) for a primitive character. Partial summation gives
\(|f|\le20q(|t|+5)^2\), and the Euler product gives \(|f(2+it)|\ge1/6\).
Borel--Carath\'eodory on the disc of radius \(35/32\) and Cauchy's
formula give \(|f'/f|\le4480\log(200q(|t|+5)^2)\) on \(15/16\le\Re s\le2\).
Average Perron's formula over \([x,x+x^{31/32}]\). On \(\Re s=15/16\)
the integrated kernel is bounded by \(10x^{31/32}/(1+t^2)\).
Removing the average costs at most \((1+x^{31/32})\log(2x)\), and
passing to an induced character costs at most \((\log_2 q)\log x\).
Orthogonality gives \eqref{eq:pnt}.
There are at most \(N^{2\delta+4\delta^2}(1+\vN)^{2k}\) tuples, both
endpoints are at most \(40DN\), and the prime powers contribute at most
\(\sqrt{40DN}\log^2(80DN)/\log 2\) per endpoint and tuple.
Since \(1-31/32-2\delta-4\delta^2>1/100\), inequality \eqref{eq:scale}
bounds these errors by \(E/100\). Also \(\log(40D)/\vN<10^{-8}\).

The signed remainder in the pair moment is the discrepancy for
\eqref{eq:classes}. The model for a sieve divisor disjoint from \(q\)
has an extra factor \(1/\varphi(d)\). In replacing this model by
\(g(d)\) times the auxiliary mass we must include the cost of
\((d,q)>1\). Every common prime exceeds \(y\); it occurs in two
reciprocal modulus sums. Before the Fourier decomposition the sieve
coefficients are bounded by \(3^{\omega_0(d)}\), and for each \(q\)
all labels together cost at most \((3k)^{\omega_0(q)}\).
Summing the two factors \(1/(p-1)\) for the common prime and using
\(\sum_{p\le N}1/(p-1)\le1+3\log(1+\vN)\) on the other primes bounds
this cost by \(N(100k/y)(20\vN)^{25k}<E/10\).
It remains to control the signed discrepancy before the Fourier
coefficients are summed. We specify it in the next section.

%% file: dispersion.tex
\section{Distribution of primes in split root classes}\label{sec:dispersion}

Choose either row \(G\in\{26,145\}\) of Table~\ref{tab:routes}. Put
\(k=k_G\), write \(b_*\) for the entry in column \(b\), and take
\(\delta,\tau_G,c_G\) from the same row. Write
\(e(t)=\exp(2\pi it)\), \(\tau(n)=\sum_{d\mid n}1\),
\(B_0=10^{18}\) and \(J_0=B_0+8\).
We give the weight normalization explicitly. Say a sequence \(\lambda\)
supported on squarefree \(t\le L\) has the following factorization bound
at level \(L\): for \emph{every} \(R_0,S_0\ge1\) with \(R_0S_0=L\)
there is a finite family \(c_i,f_i,g_i\) such that
\begin{equation}\label{eq:split}
 \lambda_t=\sum_i c_i\sum_{rs=t}f_i(r)g_i(s)\quad
 (t\le L\text{ squarefree}),\qquad \sum_i|c_i|\le1 .
\end{equation}
Here \(f_i(r)=0\) for \(r>R_0\), \(g_i(s)=0\) for \(s>S_0\),
and \(|f_i(r)|\le\tau(r)^{J_0}\), \(|g_i(s)|\le\tau(s)^{J_0}\).
The family may depend on the split. Since the sum in
\eqref{eq:root} is over squarefree \(t\) coprime to \(F\), each
factor may first be restricted to squarefree integers coprime to \(F\).
The surviving convolutions are evaluated on \((r,s)=1\).
Taking \(S_0=1\) also gives
\(|\lambda_t|\le\tau(t)^{J_0}\).

\begin{theorem}[Effective distribution in split root classes]\label{thm:roots}
For either choice of \(G\), let \(F\ge2\) be an integer and let
\(A_1,\ldots,A_k\in[1,F]\) be distinct positive integers. Suppose every
prime dividing a slope \(A_i\) or a difference \(A_i-A_j\), \(i\ne j\),
divides \(F\). For any distinct indices \(j,l\), set
\[
 a=1-A_j/A_l=A/B\quad ((A,B)=1,\ B>0),\qquad
 \mathcal P(h)=\prod_{i\ne j,l}(A_i h+A_j-A_i).
\]
Set \(v_G=(\log_2 M_G)/8,\ C_{26}=1,\ C_{145}=2^{2^{10^{24}}}\).
Let \(x>1\) and \(w_x=\frac12\log x\) satisfy
\begin{equation}\label{eq:analytic-scale}
 w_x\ge v_G,\qquad
 2^{k^8+4}\big[\log\big(10^{100}Fk(2+w_x)\big)+\log C_G\big]\le w_x^{1/1000}.
\end{equation}
Let \(1\le Q=x^\theta\le x^{2\delta}\). Sum over squarefree \(q\)
in \([Q,2Q)\cap[1,x^{2\delta}]\) with \((q,F)=1\), with any further
restriction to a subinterval allowed. Define
\(\mathcal R(q)=\{b\in(\mathbb Z/q\mathbb Z)^\times:
\mathcal P(b)\equiv0\bmod q\}\), taking one class at \(q=1\).
For each such \(q\) and each \(b\in\mathcal R(q)\), choose any complex coefficient
\(|\gamma(q,b)|\le\tau(q)^2\), independent of \(t\).
Let \(\lambda\) satisfy \eqref{eq:split} at \(L=x^{b_*}\),
independently of \(q,b\). Put
\[
 \Delta_x(q,t;b)=\sum_{\substack{h\le x,\ h\equiv1\ (F)\\
                      h\equiv a\ (t),\ h\equiv b\ (q)}}\Lambda(h)
                    -\frac{x}{\varphi(F)\varphi(qt)} .
\]
Then, uniformly in these data,
\begin{equation}\label{eq:root}
 \left|\sum_q\ \sum_{\substack{t\le x^{b_*}\\ \mu^2(t)=1,\ (t,qF)=1}}
       \sum_{b\in\mathcal R(q)}\gamma(q,b)\lambda_t
       \Delta_x(q,t;b)\right|
 \le x\exp[-(\log x)^{1/100}/4] .
\end{equation}
\end{theorem}

Every prime dividing \(A\) or \(B\) divides \(F\), so \(a\bmod t\)
is a unit. At each prime \(p\nmid F\) the roots
\(1-A_j/A_i\) are distinct units and differ from \(a\bmod p\).
For squarefree \(q\), CRT therefore gives
\(|\mathcal R(q)|=(k-2)^{\omega_0(q)}\); different prime factors
of \(q\) may select different coordinates. The absolute value in
\eqref{eq:root} is taken after the signed sums over both moduli.

\paragraph{Inputs and proof of the distribution bound.}
Three preliminary results enter unchanged: the fourfold case of
Heath--Brown's identity \cite{HB}, the grouping lemma for
\(7/24<\sigma<1/3\), and Poisson summation in a single progression
(\cite[Lemmas 2.1, 2.3 and 3.1]{Zheng}). The first identity is
multiplied on both sides by the same roughness indicator of the
product. The resulting indicator factors among the variables. The
second lemma is applied to the logarithms of the lower endpoints of one
box divided by the logarithm of their product, so their sum is one.
For the third, the relevant class is first fixed by CRT; the root
labels are summed only after Poisson summation.
In \cite[Definition 1.1 and Theorem 1.1]{Zheng} the main weight
admits a convolution of two \(1\)-bounded factors for each split,
and the other coefficient is \(\gamma_q\) at a single prescribed
integer residue \(a_2\bmod q\). Here \eqref{eq:split} allows a sum of
divisor-bounded convolutions. The fixed progression modulo \(F\),
rational main residue, and separate coefficients for all \(b\in\mathcal R(q)\)
are retained in the following steps.
\begin{itemize}
\item In Type I we follow the squaring in \cite[Section 7]{Zheng}.
The fixed modulus and root label are separated before the square.
For \(G=26\) the averaged exceptional-spectrum bound of
Appendix~\ref{app:spectral} gives \eqref{eq:typeI}. For \(G=145\)
the same complete sum is bounded by \eqref{eq:classical-K}.
\item In Type II the three dispersion terms follow the decomposition
of \cite[Sections 3 and 5]{Zheng}. Below we derive their common density
\eqref{eq:density} with an explicit ratio estimate \eqref{eq:ratio},
retain both root labels in the CRT phase, and count compatible classes
in \eqref{eq:second-cauchy}. The resulting coefficients enter
\eqref{eq:spectrum} with \(G_{\rm fix}\) for \(G=26\) and
\eqref{eq:classical-K} for \(G=145\).
\item The small-modulus bound, short-box errors and common starting
point are quantified in this section. The denominator-scale applications
are in Sections~\ref{sec:threshold} and~\ref{sec:classical}.
In particular the error in \eqref{eq:root} has an absolute prefactor.
\end{itemize}
For each bilinear box one first chooses its two capacities, then
expands \eqref{eq:split}. The estimate for each convolution in that
box is uniform in its two factors. Summing with \(\sum|c_i|\le1\)
costs at most the box bound, even when the next box uses a different
decomposition. The final sum over boxes is taken in the proof of
Theorem~\ref{thm:roots} at the end of this section.

\subsection{Small moduli and preparation of the bilinear sums}
Throughout this section write \(\vx=\log x\),
\(\epsilon_0=\tau_G/2\),
\(\mathfrak b=x^{10^{-23}}\), and \(\mathfrak a=x^{10^{-18}}\).
For every \(v'\ge w_x\) the scale inequality in \eqref{eq:analytic-scale}
continues to hold at \(v'\), by monotonicity of
\((v')^{-1/1000}\log(10^{100}Fk(2+v'))\) above \(v_G\).
This covers the product scales of the retained boxes, all at least
\(x\exp(-2\vx^{1/50})\ge\sqrt x\). In particular it gives
\begin{align}
 (100Fk(2+\vx))^{2^{k^8}}&\le \exp(\vx^{1/1000}),\label{eq:divbudget}\\
 F^{100}e^{1000\vx^{7/12}}(2+\vx)^{1000}
        \max_{n\le x^{10k}}\tau(n)^{k^3}&\le\mathfrak b .\label{eq:point}
\end{align}
For the second inequality use
\(\tau(n)^h\le n^{h z}(1-2^{-z})^{-h2^{1/z}}\), obtained by splitting
the primes at \(2^{1/z}\), with \(z=10^{-25}k^{-4}\).
The logarithm of the constant factor is less than \(2^{k^5}\).

For a main modulus block \(t\sim x^\xi\), \(Q=x^\theta\), first take
\(\xi+\theta<1/2-\tau_G\). All complete moduli are then at most
\(x^{1/2-\epsilon_0}\). We use the mean bound
\[
 \sum_{h\le x^{1/2-d}}\max_{(c,h)=1}
   |\psi(x;h,c)-x/\varphi(h)|
 \le 10^{13}(1+\vx)^8x^{1-d},\qquad 0<d\le10^{-3}.
\]
To see this, group primitive characters by conductor \(r\), using
\(\sum_{r\mid h,\ h\le x}1/\varphi(h)\le(1+\vx)^2/\varphi(r)\).
Up to \(x^{1/128}\) use the individual character bound in the proof
of \eqref{eq:pnt}. On \(R<r\le2R\) above this point the primitive
mean-value theorem \cite[Theorem 1.2]{AH}, after division by \(R\),
gives
\(2000\vx^{7/2}(x/R+\sqrt xR+x^{2/3}\sqrt R+x^{5/6})\).
There are at most \(2\vx\) blocks. The principal and induced-character
errors are covered by the displayed bound. Each complete modulus has
multiplicity at most \(\tau(h)^{h_0}\), where
\(h_0=2B_0+100+\lceil\log_2 k\rceil\).
The same prime split with \(z=d/(4h_0)\), \(d=\epsilon_0\), costs
at most \(C_{h_0}x^{d/4}\), with \(\log C_{h_0}<2^{10^{31}}\).
This yields a total error at most \(x^{1-d/2}\).

In the other blocks compare first with the sum in the fixed class modulo
\(F\), restricted to \((h,qt)=1\) and divided by \(\varphi(qt)\).
By \eqref{eq:pnt}, the relative cost is bounded by
\((10^8x^{-1/32}\log(200Fx)+\vx^2/x)e^{\vx^{1/1000}}\).
Discard prime powers with least prime factor at most \(w_0=e^{\vx^{1/4}}\).
There are at most \(2w_0\vx\) of them, and their multiplicities
are bounded by \eqref{eq:point}, since \(t\mid Bh-A,\ q\mid\mathcal P(h)\).
The roots of the original linear factors are all less than one.
Apply the fourfold Heath--Brown identity with the roughness
restriction on each factor, as in \cite[Section 9.1]{Zheng}.
There are at most eight factors with coefficients \(1,\log,\mu\).
Discard products below \(x\exp(-\vx^{1/50})\), and partition each
factor into intervals of endpoint ratio \(1+\exp(-\vx^{1/100})\).
Endpoint boxes have products in bands of length at most
\(20xe^{-\vx^{1/100}}\). The divisor mean below gives relative errors
\(e^{-\vx^{1/50}/2}\) and \(e^{-\vx^{1/100}/2}\), respectively.
The total number of interior boxes, including the fixed classes,
dyadic splits and their interval Fourier costs, is at most
\(\exp(12\vx^{1/100})\).

Put \(l_0=1/2-\theta-\tau_G\),
\(\sigma=2917/10000+c_G(\xi-l_0)\).
By \cite[Lemma 2.3]{Zheng}, applied with logarithms relative to the
product of the lower box endpoints, one has either a smooth factor
of length \(M_b=x^m\), \(m\ge\sigma\), or a partial product of length
\(V=x^\nu\) with \(1-3\sigma\le\nu\le1/4\).
A M\"obius factor has length at most \(x^{1/4}\).
Here and below ideal lengths ignore the ratio between \(x\) and this
product, at most \(\exp(2\vx^{1/50})\). Split \(t=rs\) with capacities
\(x^{b_*-s_0},x^{s_0}\), taking \(s_0=\sigma-3\theta-\tau_G\)
in Type I and \(S_0=Vx^{-\tau_G}\) in Type II. In the latter case
\(s_0=\nu-\tau_G\) in ideal exponents.
The actual dyadic lengths \(R,S'\) of \(r,s\) consequently have ideal
exponents \(\rho,s'\) satisfying
\begin{equation}\label{eq:vertices}
 \xi-s_0\le\rho\le b_*-s_0,\qquad s'=\xi-\rho.
\end{equation}
We have \(RS'/x^\xi\in[1/4,2]\), and projecting \(\log_x R\) along
the line \(\rho+s'=\xi\) onto the capacity interval changes each
length by a factor at most \(\mathfrak b^4\). The condition on \(rs\)
can be separated by a Fourier interval as in the preceding section.

\subsection{Type I}
\begin{lemma}[Type I box]\label{lem:type-i-box}
In a retained Type I box with lengths \eqref{eq:vertices}, the absolute
discrepancy from the restricted fixed-class mean is at most
\(x\exp(-\vx^{1/30}/4)\) for a single normalized convolution.
\end{lemma}
\begin{proof}
Write \(h=mn\), with \(m\) the smooth variable, \(M_bV\) its
product scale. Take \(Y=e^{\vx^{1/16}}\).
Detect \((r,s)=1\) by \(\sum_{\ell\mid(r,s)}\mu(\ell)\), extending
the rational condition to the modulus \(rs\) in the expanded sum.
For \(\ell>Y\) the actual product has \(\ell^2\mid Bmn-A\);
the union has at most \(8x/(Y-1)+2\sqrt{8Fx}\) elements. The
divisor second moment below handles the multiplicity. The comparison
term has a tail in \(\sum_{\ell>Y}\tau(\ell)^{4h_0+4}/\ell^2\).
Smooth the ends of the \(m\)-interval across \(M_b e^{-\vx^{1/30}}\).
The corresponding divisor mean bounds both boundary strips by
\(xe^{-\vx^{1/30}/2}\) before the small divisors are enumerated.
Truncate the inclusion-exclusion for rough \(m\) at
\(\lfloor \vx^{1/3}\rfloor\) primes. Its pointwise error is bounded by
\(2e^{-\vx^{1/3}}(2e)^{\omega_0(m)}\), and each retained divisor
\(e_0\) is at most \(\exp(\vx^{7/12})\).
Substitute \(m=e_0m', n'=e_0n\), \(r=\ell r',s=\ell s''\).
In the following phases \(n\) denotes the rescaled \(n'\).

Poisson summation in \(m'\) gives density \(1/(Fqrs)\), the same
as in the comparison term. The latter's rounding error per progression
is at most \(2(2+\vx)\tau(qrs)/\varphi(qrs)\) by inclusion-exclusion.
With Poisson index \(h\) the three CRT phases are \(h\) times
\[
 A\frac{\overline{BFqn}}{rs},\qquad
 b_q\frac{\overline{Frsn}}q,\qquad
 \frac{\overline{qrsn}}F .
\]
The common cutoff is \(H_*=\mathfrak a^3 QRS'/M_b\).
The discarded frequencies cost at most \(x^{-100}\) per configuration:
integrate \(10^{20}\) times by parts using an interval cutoff obtained
by convolving \(10^{20}+1\) uniform densities on the transition scale.
There are fewer than \(x^{10}\) configurations with their divisor
weights. Thus only \(m\le\theta+\xi\) is needed up to a length factor
\(\mathfrak a^4\). Mellin inversion separates the transform on each
signed dyadic frequency block at absolute integral cost at most
\(\mathfrak a^{12}\) after extracting the length of \(m'\):
on \(|t|\le4\) the argument has the form \(z_0 e^t\),
\(|z_0|\le\mathfrak a^4\), and two derivatives of the normalized
Fourier transform are at most \(10^4(2+\vx)\) before the change of
argument.

Fix \(q,b_q,s'',n\) and the classes of \(r',h\bmod Fq\).
The last two phases are constant inside each class.
Write \(i_r,i_h\bmod Fq\) for these classes. At fixed Mellin parameters the
inner sum in Cauchy's inequality is
\[
 Z_{i_r,i_h}(s'',n)=
 \sum_{\substack{r'\equiv i_r,\ h\equiv i_h\ (Fq)\\
                 (BFqn,\ell^2r's'')=1}}
 a_{r'} b_h\,
 e\!\left(\frac{Ah\overline{BFqn}}{\ell^2r's''}\right).
\]
Here \(a_{r'}\) contains the \(r\)-weight and \(b_h\) includes the
signed frequency cutoff. Reciprocal lengths and Mellin powers separate
in \(r',s'',n,h\). All conditions on \(s'',n\) alone, including
\(e_0\mid n\), can be dropped in the nonnegative sum of
\(|Z_{i_r,i_h}(s'',n)|^2\). At this point insert the smooth
rectangle of Appendix~\ref{app:spectral} as a majorant of the two
intervals. After opening the square a common inverse exists modulo
\(\ell^2r_1'r_2's''\), since it exists in both individual terms.
Reducing it to each denominator gives the phase
\[
 e\left(A(h_1r_2'-h_2r_1')
          \frac{\overline{BFqn}}{\ell^2r_1'r_2's''}\right).
\]
The square prefactor is at most
\(\mathfrak a^{30}xQM_b/(R^2S')\), by counting at most
\(\mathfrak b^6Q^3S' V\) outer choices and using the Poisson normalization
\(M_b/(QRS')\).
On the zero determinant write \(r_1'=d a',r_2'=d b'\),
\((a',b')=1\), and \((h_1,h_2)=z(a',b')\). Summation over
\(\max(a',b')\) costs at most \(8RH_*(1+\log(2R))\) choices
of these four variables. The diagonal bound, divided by \(x\), is
\(\mathfrak a^{20}(Q^3S'/M_b)^{1/2}\).

For a nonzero determinant, fix \(r_1'r_2'\) and the determinant.
There are at most \(\tau(r_1'r_2')\) factorizations, and on each
corresponding line at most \(1+4H_*(r_1',r_2')/(R/\ell)\) pairs.
For \(H_*\ge Q\) the congruences on the two \(r'\)'s and on the two
\(h\)'s save a factor \(q\) each in the first term. In the gcd term
use \(\sum_{a,b\le2R}(a,b)\le4R^2(1+\log(2R))\).
The squared coefficient norm is at most
\(\mathfrak b^{20}(R^2H_*^2/Q+RH_*^3)\le2\mathfrak b^{20}R^2H_*^2/Q\);
here \(QH_*/R<1\) by \eqref{eq:vertices}. For \(H_*<Q\) the frequencies
have the same sign, satisfy \(|h_i|\le H_*<Q\le q\), and agree modulo
\(q\), so \(h_1=h_2=h\). Once the ordered factors \(r_1',r_2'\) of the
fixed product are chosen, the nonzero value of \(Ah(r_2'-r_1')\) determines
\(h\). Counting \(r_1'\equiv r_2'\bmod q\) gives
\(O((R^2/q+R)H_*)\) triples per \(q\). Since \(Q\le R\), summing and
including the divisor weights gives squared norm at most
\(\mathfrak b^{20}R^2H_*\). The outer count gains \(H_*/Q\) from the
occupied frequency classes, so the net factor, including the norm
increase \(\sqrt{Q/H_*}\), is \(\sqrt{H_*/Q}\le1\).
To apply Appendix~\ref{app:spectral}, write the determinant phase
above as \(e(w\overline{ud}/(v'c))\). For each fixed small divisor
choice the identification is
\[
 (u,v',w,c,d)=(BFq,\ell^2r_1'r_2',A(h_1r_2'-h_2r_1'),s'',n).
\]
In the opened sum the class labels have disappeared: a pair contributes
exactly when \(r_1'\equiv r_2'\) and \(h_1\equiv h_2\bmod Fq\).
These conditions involve only variables entering \((u,v',w)\).
The remaining joint condition on the free variables \(c=s'',d=n\)
is exactly \((ud,v'c)=1\). Indeed \((BFqn,\ell^2r_1'r_2's'')=1\)
allows the change of inverse from each original denominator, including
when \((r_1',r_2')>1\). The five ideal lengths are
\((Q,R^2,RH_*,S',x/M_b)\) up to the fixed and small divisor factors.
For \(G=145\), Section~\ref{sec:classical} bounds this rectangle and
the zero determinant with the classical spectral input. We now treat \(G=26\).
The Poisson zero contributes
\((Q^5R^2S'/M_b^3)^{1/4}\) to the relative error before length
perturbations. For the other frequencies use the averaged bound
\eqref{eq:spectrum}. To track the powers, set \(H_0=QRS'/M_b\)
at the ideal lengths and \(L_{\rm sp}=QR^2\). Then the natural
Poisson length is \(P_0=R^2S'M_b/x\), and the spectral prefactor
\(DU\sqrt{VP_0}=QR^2\sqrt{S'x/M_b}\) in the notation of Appendix~\ref{app:spectral}.
The bound on the coefficient norm contributes \(RH_0/\sqrt Q\).
Multiplying these two factors by the first Cauchy prefactor
\(xQM_b/(R^2S')\), squaring and dividing by \(x^4\) gives
\(Q^5R^4S'/(xM_b)\). The factor still to be inserted is
\(\max(1,(S'^2R^2/L_{\rm sp}^{2-\alpha})^{2r_0})\);
the divisor factor of \(G_{\rm av}\) is in the budget of
Appendix~\ref{app:exponents}. With \(l=\theta+2\rho\) and
\(B_1=5\theta+4\rho+s'-1-m\), the fourth power of the relative
error has exponent
\begin{equation}\label{eq:typeI}
 \max\{B_1,\ B_1+(7/32)(2s'+2\rho-(2-1/16)l)\}.
\end{equation}
In fact \(C^2V/L^{2-\alpha}\) in \(G_{\rm av}\) has exponent
\(2s'+2\rho-(2-\alpha)l\). Using \(G_{\rm fix}\) in its place
would give \(2s'-\theta\) inside the positive part. The condition
\(P_0\le L^{375/512}\) is
\(2\rho+s'+m-1\le(375/512)l\).
For example, take \(\theta=0,\ \xi=b_*,\ m=\sigma,\
s'=s_0,\ \rho=b_*-s_0\). Zheng's Type I condition
\(Q^4R^3S'^2<xM_b\) misses by a positive exponent greater than
\(0.019\). In our fourth-power bound \(G_{\rm fix}\) gives an
exponent greater than \(0.089\), whereas both branches of
\eqref{eq:typeI} are below \(-0.0087\) at this vertex.
The check over the full range is in Appendix~\ref{app:exponents}.
Converting all branches to the unsquared bound and allowing
\(\mathfrak a^{150}\) leaves a relative saving \(x^{-\tau_{26}/4}\).
For either row the smoothing strips cost \(xe^{-\vx^{1/30}/2}\). For the large
\(\ell\) tail, Cauchy with the one-column divisor estimate below costs
at most \(x e^{\vx^{1/1000}}(8/(Y-1)+2\sqrt{8F/x})^{1/2}\);
the reciprocal-modulus tail gains \(Y^{-1/2}\).
The truncated roughness expansion gains \(e^{-\vx^{1/3}}\)
before the \(Y\) choices of \(\ell\). These terms, the rounding
errors and the Fourier tail fit the stated bound by \eqref{eq:analytic-scale}.
\end{proof}

%% file: type-ii.tex
\subsection{Type II and the two root labels}
We will use the following elementary inequality when a congruence
couples one short variable to one of the outer variables.

\begin{lemma}[Compatible classes before and after Cauchy]\label{lem:class-lift}
For each block \(g\), let \(a_g,b_g\ge1\) be integers. For an outer
index \(i\in E_g\) let \(z_i\bmod a_g\) be prescribed. Suppose the
map \(i\mapsto y_i\) has fibers of size at most \(D_g\).
For \(u\bmod a_g b_g,\ h_0\bmod b_g\) let
\[
 I_{g,y}(u,h_0)=
 \sum_{\substack{n\equiv u\ (a_g b_g)\\h\equiv h_0\ (b_g)}}T_{g,y}(n,h)
\]
with finitely supported complex summands. Give each compatible record
\((g,i,u,h_0)\), \(u\equiv z_i\bmod a_g\), an arbitrary coefficient
of absolute value at most one. The square of the absolute value of the
weighted sum of \(I_{g,y_i}(u,h_0)\) is at most
\[
 \left(\sum_g |E_g|b_g^2\right)
 \sum_g D_g\sum_{y\in y(E_g)}
       \sum_{u\bmod a_g b_g,\ h_0\bmod b_g}|I_{g,y}(u,h_0)|^2 .
\]
\end{lemma}
\begin{proof}
The projection from classes modulo \(a_g b_g\) to classes modulo \(a_g\)
has fibers of size \(b_g\), including when \((a_g,b_g)>1\).
Thus there are \(b_g^2\) records per outer index. Apply Cauchy on
these records. In its second factor, a sum of nonnegative squares,
extend \(u\) to all classes. The inner square now depends on \(i\)
only through \(y_i\); sum over the fibers of this map. Finally the
unrestricted class sum, expanded at fixed \(g,y\), is exactly
\[
 \sum_{\substack{n\equiv n'\ (a_g b_g)\\ h\equiv h'\ (b_g)}}
    T_{g,y}(n,h)\overline{T_{g,y}(n',h')}.
\]
Each pair determines its own two classes. This identity is used after
the enlargement and includes its full cost, also when \(n,n'\) run
over very short intervals.
\end{proof}

\begin{lemma}[Type II box]\label{lem:type-ii-box}
For a retained Type II box and one normalized convolution the absolute
discrepancy from the restricted fixed-class mean is at most
\(x\exp(-\vx^{1/16}/40)\).
\end{lemma}
For its proof, \(V=x^\nu\) is the short variable and \(M_bV\) is the product scale.
Write \(S'\) for the dyadic length of \(s\), \(K=V/S'\), and
\(R_*=M_bV^2/S'\). Fix the class of the short variable modulo \(F\).
Rescale the long variable by \(B\) so that the main root becomes the
integer \(A\). Its class and divisibility restrictions are absorbed in
the coefficient of the long variable by Cauchy's inequality.
We call the resulting integer main root \(a\) in this subsection.
The two copies of a congruence after opening the square have
\(U_i=q_i r_i,\ A_i'=sU_i,\ g=(U_1,U_2)\),
\(A_*=[A_1',A_2']\) and unit residues \(c_i\bmod A_i'\).
To see which weights survive the first Cauchy inequality, for one
column of modulus \(A'=sqr\) and class \(c\) write
\[
 D_{q,r,s,b}(m,n)=
   1_{mn\equiv c\bmod A'}-\frac{1_{(mn,A')=1}}{\varphi(A')}.
\]
For a fixed short class \(n\equiv v_F\bmod F\), replace the original
long index \(m'\) by \(m=Bm'\). Put
\(\widetilde\alpha_m=\alpha_{m/B}\) on \(B\mid m,\ m/B\equiv
\bar v_F\bmod F\), and zero elsewhere. In the rescaled column \(c\)
is \(A\bmod rs\) and \(Bb\bmod q\). Write \(\beta_n\) for the short
coefficient restricted to \(v_F\bmod F\). After separating the interval
in \(rs\), a single convolution has discrepancy
\[
 \sum_{m,s}\widetilde\alpha_m g_i(s) Z_{m,s},\qquad
 Z_{m,s}=\sum_{\substack{q,b,r,n\\(s,qr)=1}}
   \gamma(q,b) f_i(r)\beta_n D_{q,r,s,b}(m,n).
\]
Here \(q,r\) retain their supports and \((q,r)=1\); the interval twists
are included in \(f_i,g_i\). With \(f\ge0\) and \(f\ge1\) on the rescaled long box,
\[
 \left|\sum_{m,s}\widetilde\alpha_m g_i(s) Z_{m,s}\right|^2
 \le \|\widetilde\alpha\|_2^2\|g_i\|_2^2
       \sum_{s\in I_s,\,(s,F)=1}\sum_m f(m)|Z_{m,s}|^2 .
\]
The squarefree support of \(g_i\) can be enlarged here. The interval
\(I_s\) is dyadic; take \(f(m)=\phi(m/M_f)\), with \(M_f=BM_b\)
and the majorant \(\phi\) of Appendix~\ref{app:spectral}.
Opening \(D_1D_2\) gives the actual square, minus twice the real
part of the mixed term, plus the comparison square.
Both columns retain \((n_i,A_i')=1\). After averaging the short classes,
their common zero-frequency density relative to this restriction is
\begin{equation}\label{eq:density}
 \frac{\varphi(A_*)}{A_*\varphi(A_1')\varphi(A_2')}
 =\frac{1}{A_*\varphi(sg)} .
\end{equation}
Indeed \((sU_1,sU_2)=sg\), and prime by prime
\(\varphi(a)\varphi(b)=\varphi((a,b))\varphi([a,b])\).
This also covers every nonsquarefree \(s\) in the enlarged sum.
The square prefactor is at most \(M_b S'\exp(\vx^{1/1000})\) with the
fixed rescaling absorbed as in \eqref{eq:point}.

\begin{lemma}[Divisor moment in one progression]\label{lem:progression-moment}
Let \(0<\alpha\le1\) and let \(j\ge1\) be an integer.
On an interval of length \(Y_1\) in \([1,X_1]\) with \(Y_1/q\ge X_1^\alpha\),
any residue class satisfies
\[
 \sum_{n\in I,\ n\equiv c\ (q)}\tau(n)^j
 \le 2^{1+4j/\alpha}(Y_1/q)\tau(q)^{bj+1}
                   (1+\log X_1)^{2^{bj}},\quad b=\lceil4/\alpha\rceil+1 .
\]
\end{lemma}
\begin{proof}
Discard the at most \(4/\alpha\) prime factors, counted with
multiplicity, above \(X_1^{\alpha/4}\). Pack the remaining factors in at
most \(b\) groups of product at most \(X_1^{\alpha/2}\), closing a group
when the next prime would overflow. Use the group of largest divisor
weight, sum over its possible products \(d\mid n\), and count multiples
of \(d\) in the progression by \(2Y_1(q,d)/(qd)\).
Grouping by \((q,d)\) and using \(\tau^h\le\tau_{2^h}\) gives the bound.
\end{proof}

In the base region \(mn_i\equiv a\bmod s\), there are two short
progressions with \(V/S'\ge x^{\tau_G}/2\).
For fixed \(m,s\), apply this bound with \(\alpha=\tau_G/20\) to
\(n_i,(mn_i-a)/s\), and to each nonzero linear factor of \(\mathcal P\)
at the rescaled product. The progression moduli are \(s,m,|A'|ms\),
respectively, for a leading coefficient \(A'\). The values are below
\(x^3\) per linear factor. Apply H\"older in each column, then sum the
remaining divisor weights in \(m,s\). With weights comprising the
two columns' modulus multiplicities and the bilinear coefficients,
their squared sum is at most \(R_*\exp(\vx^{1/1000})\).
One may use exponent \(100(B_0+20+\lceil\log_2 k\rceil)\)
on each of at most \(k+2\) factors per column. H\"older gives orders
below \(k^3\), the progression bound leaves powers below \(k^6\) on
\(m,s\), and all resulting constants and logarithms fit
\eqref{eq:divbudget}. One column gives the corresponding interval
estimate used in Type I and at product endpoints.

\begin{lemma}[Ratios of rough short variables]\label{lem:short-ratios}
For a Type II box as above, let
\(\beta\) be the convolution of the rough interval factors in the
short variable, and let \(|\alpha_n|\le(2+\vx)^8\tau(n)^8\) on the
same dyadic interval. For \(H_1\le V e^{-3\sqrt \vx}\) one has
\begin{align}
 \sum_{h\le H_1}\max_{(c,h)=1}\bigg|
 \sum_{\substack{m\equiv cn\ (h)\\(mn,h)=1}}\alpha_m\beta_n
 -\frac1{\varphi(h)}\sum_{(mn,h)=1}\alpha_m\beta_n
 \bigg| \le V^2e^{-\sqrt \vx/2}. \label{eq:ratio}
\end{align}
\end{lemma}
\begin{proof}
For a nonprincipal primitive character of conductor \(r\le e^{\sqrt \vx}\),
and any extra coprimality modulus \(d\le x\), separate the longest
factor of \(\beta\), of length parameter \(T\ge V^{1/8}/2\ge x^{1/128}\).
For a M\"obius factor use
\(|\sum_{n\le T}\mu(n)\chi(n)|\le2000T^{1-10^{-5}}\)
when \(r\le T^{10^{-6}},\ T\ge e^{10^6}\).
For this bound the disc argument for \eqref{eq:pnt} gives
\(|1/L(s,\chi)|\le6(5000r)^{140}(1+|\Im s|)^{280}\)
at \(\Re s=15/16\). Average the endpoint multiplicatively over 400
copies of \([1,\exp(T^{-10^{-5}})]\) with logarithmic measure.
After moving the contour the bound is \(10^{1200}T^{15/16+0.004+0.00014}\);
removing the average costs at most \(1000T^{1-10^{-5}}\).
To enforce roughness and \((n,d)=1\), convolve with the indicator
of integers supported on \(p\le w_0\) or \(p\mid d\), splitting the
convolution at \(\sqrt T\). On the tail use Rankin's bound with exponent
\(1/\log w_0\). Its Euler product costs at most
\(10^6\tau(d)^2(2+\log w_0)^{20}\). For the factor \(1\) use
M\"obius inclusion-exclusion and the character period on the first
part. The logarithm follows by partial summation. Together the remaining
seven factors cost at most \(2^9(V/T)(2+\vx)^7\). Thus the bound for
the short convolution is
\[
 10^{15}\tau(d)^2V(2+\vx)^{40}
 (e^{-\vx/(3\cdot10^7)}+e^{-\vx^{3/4}/300}).
\]
Expand the ratio condition by characters and group by conductor.
The small conductors cost at most
\(2\cdot10^{15}V^2(2+\vx)^{313}e^{\sqrt \vx}\) times the parenthesis.
On \(r\sim R>e^{\sqrt \vx}\), fix \(d=h/r\). The multiplicative large
sieve and Cauchy cost \((2V+4R^2)\|\alpha\|_2\|\beta\|_2/(R\varphi(d))\).
The norm product is at most \(2V(2+\vx)^{66000}\), by ordinary divisor
means. Summing gives at most \(100V^2(2+\vx)^{66004}e^{-\sqrt \vx}\).
These estimates prove \eqref{eq:ratio} under \eqref{eq:analytic-scale}.
\end{proof}

\begin{lemma}[Cancellation of zero frequencies]\label{lem:zero-ii}
In the three dispersion terms above, restoring the short variables to
their unit classes gives the common density \eqref{eq:density}.
The arithmetic truncations and zero-frequency errors together cost at
most \(R_*\exp(-\vx^{1/16}/16)\).
\end{lemma}
\begin{proof}

For the comparison square, inclusion-exclusion for \((m,A_*)=1\)
gives \eqref{eq:density} with total rounding cost at most
\(V^2 e^{\vx^{1/1000}}/S'\). In the mixed term truncate the M\"obius
divisor \(u\mid(m,U_2)\) at \(Y=e^{\vx^{1/16}}\).
For fixed \(m,s\), write \(u=u_1u_2\) with \(u_1\mid q_2,u_2\mid r_2\).
Summing the reciprocal modulus weights over these multiples gains
\(1/u\), up to divisor factors. Thus the tail costs at most
\(R_*e^{\vx^{1/1000}}/Y\), using the one-column estimate for the actual
congruence. For the retained divisors \(usU_1<x^{0.56}\) and
\(M_b>x^{0.74}\). Poisson summation with a nonnegative smooth majorant
for the long interval gives a negligible nonzero frequency term
(integrate 100 times). Completing the zero frequency by
\(\sum_{u>Y}\tau(u)^{4h_0+4}/u^2\le Y^{-1/2}3^{2^{4h_0+4}}\)
yields \eqref{eq:density}.

For the actual square discard \(n_1=n_2\). Truncate each cross-column
common divisor between \(q_1,r_1\) and \(q_2,r_2\) at \(Y\), so that
\(g\le Y^4\). For a divisor \(e_0>Y\) of both moduli, fix \(s,e_0,n_1\)
and the two labels modulo \(e_0\). The choices of \(n_2,m\) are each
in one class modulo \(e_0s\). In the \(r_1,r_2\) intersection
\(e_0s\mid n_1-n_2\); in all other intersections \(e_0\le2Q\).
The unweighted cost is at most
\(10^4(R_*Y^{-1/2}3^{(k+1)^2}+M_bV(2+\vx)^{(k+1)^2})\):
the label counts at a prime are at most \(k+1\), and
\(\sum_{e_0>Y}(k+1)^{2\omega_0(e_0)}/e_0^2
 \le Y^{-1/2}3^{(k+1)^2}\).
Discard \((n_1,n_2)>1\) at unweighted cost
\(10^4(R_* /(w_0-1)+M_bV(2+\vx)^2)\), by fixing a prime
\(p\mid n_1\) and counting the class of \(n_2\bmod ps\).
Bound these exceptional sets with Cauchy and the base-region
second moment. Also truncate \(\omega_0(q_i),\omega_0(r_i)\)
at \(\vx^{1/3}\) using \(e^{\omega_0(t)}\le\tau(t)^2\).

The two actual classes are compatible when \(n_2/n_1=c_2/c_1\bmod gs\);
their density then is \(1/A_*=g/(sU_1U_2)\). In this zero frequency
restore the discarded short-variable pairs to apply \eqref{eq:ratio}.
The diagonal costs a relative \(S'/V\) before divisor weights.
For a common prime of \(n_1,n_2\) the same progression count as above
applies with \(M_b/s\) in place of the count of \(m\).
For \(p\mid n_i\) and \(p\mid U_j\), \(p\nmid gs\), the reciprocal
modulus sum gains \(1/p\), then \(\sum_{p\mid n_i,\ p>w_0}1/p\le\tau(n_i)/w_0\).
These costs absorb \(Y^4\) and the divisor means.
Apply \eqref{eq:ratio} on moduli \(Fgs\le V e^{-3\sqrt \vx}\), imposing
the original fixed class on the first short variable and ratio one modulo
\(F\). In the mean use the small-conductor bound just proved to restore
the second variable's class modulo \(F\). The resulting factor is
\(1/\varphi(gs)\), giving \eqref{eq:density}. Restoring the common
divisors \(e_0>Y\) here costs two reciprocal modulus factors \(1/e_0\).
Altogether the zero-frequency comparisons, relative to \(R_*\), cost
at most \(\exp(-\vx^{1/16}/16)\), including the change of sign and
multiplicity in the mixed term.
\end{proof}

\begin{lemma}[Nonzero Type II frequencies]\label{lem:nonzero-ii}
After the truncations of Lemma~\ref{lem:zero-ii}, the nonzero
Poisson frequencies of the actual square contribute at most
\(R_*\exp(-\vx^{1/16}/16)\) in absolute value.
\end{lemma}
\begin{proof}
Fix \(\Delta=g\), its allocation, and the unit classes of the short
variables modulo \(\Delta\). Strip the factors of \(\Delta\) from the
four squarefree moduli, retaining the names \(q_1,r_1,q_2,r_2\) for
the pairwise coprime remainders. Write \(J_q=q_1q_2\), \(t=(n_1-n_2)/s\),
\(L_0=q_1q_2r_1r_2s\), and let \(m_0\) be the required class modulo
\(\Delta\). In a compatible record put \(C_0=\Delta q_1q_2r_1r_2\)
and denote its simultaneous long residue by \(m_*\). The contribution
before summing the two columns' coefficients is exactly
\[
 \sum_{h\ne0}\frac{\widehat f(h/(C_0s))}{C_0s}
                      e\big(hm_* /(C_0s)\big).
\]
With \(b_1,b_2\) now denoting the rescaled labels, \(m_* /(C_0s)\)
is congruent modulo one to
\begin{align*}
 &\frac{a}{\Delta L_0 n_1}
 + at\frac{\overline{\Delta q_1r_1 n_2}}{q_2r_2 n_1}
 +(b_1-a)\frac{\overline{\Delta q_2r_1r_2 s n_1}}{q_1}\\
 &\hspace{18mm}
 +(b_2-a)\frac{\overline{\Delta q_1r_1r_2 s n_2}}{q_2}
 +(m_0-a\bar n_1)\frac{\overline{L_0}}{\Delta}.
\end{align*}
Indeed, put \(D_1=\Delta q_1r_1,\ D_2=q_2r_2\). Choose integers
\(u,v\) with \(D_1 n_2 u-1=D_2n_1v\). Since \(ts=n_1-n_2\),
\[
 m^\circ=a(D_1u-D_2v),\qquad
 m^\circ n_1-a=at sD_1u,\qquad m^\circ n_2-a=at sD_2v .
\]
This gives the first two fractions by dividing \(m^\circ\) by
\(C_0s\). Adding the CRT projectors at \(q_1,q_2,\Delta\) gives the
last three. The identities retain divisibility by \(r_i s\) even if
\((r_i,s)>1\), which will be used when extending the sum below.
Before extension, the two original unit conditions are
\((n_i,\Delta q_i r_i s)=1\). The retained pairs have \((n_1,n_2)=1\);
as \(s\mid n_1-n_2\), this already gives \((n_1n_2,s)=1\).

Set \(Z_0=e^{\vx^{1/8}}\). Allow \(p>Z_0\) dividing \(s,r_i\) before
taking absolute values over frequencies. By Poisson inversion and
positivity of the long majorant, a newly included nonzero sum costs
at most its actual count plus its zero frequency. If \(p\mid s,r_1\)
the actual products satisfy \(ps\mid mn_1-a,\ s\mid mn_2-a\).
The base-region count is at most
\(10^4(R_* /(Z_0-1)+M_bV(2+\vx)^2)\) after summing over \(p\mid s\).
The zero density gains \(1/p\) in each of the \(s\) and \(r_1\)
sums and costs at most \(R_*Y^4 e^{\vx^{1/1000}}/(Z_0-1)\).
Treat the remaining coprimality with \(Fr_1r_2\) by a M\"obius divisor
\(\ell=\ell_0\ell_1\ell_2\) with \(\ell_0\mid\operatorname{rad}(F)\),
\(\ell_i\mid r_i\). Its logarithm is at most \(3\vx^{11/24}\).
Write \(r_i=\ell_i r_i'\).
The natural Poisson cutoff is \(\mathfrak a^3Q^2R^2S'/M_b\);
after truncation extend the frequency sequence by zero to
\(H_*=\max(\mathfrak a^3 Q^2R^2S'/M_b,Q^2)\).
The small real phase in the first summand above costs at most
\(R_* x^{-1/3}\). For each configuration the absolute phase
error is at most \(|a|\mathfrak a^5/(M_bV)\), its total Fourier
weight is at most \(\mathfrak b^{10}\mathfrak a^3\), and there
are at most \(\mathfrak b^{10}Q^2 R^2 S' V^2\) configurations.
Here \(QRS'< x^{0.55}\), \(M_b>x^{0.74}\) and \(M_bV>x^{0.99}\).

Fix \(n_2\bmod |t|\ell\Delta J_q\) and \(h\bmod\Delta J_q\).
The condition \(\ell\mid s\) fixes the first class modulo \(|t|\ell\)
to be \(n_1\), leaving at most \(\Delta J_q\) choices for it. All three
CRT corrections are constant in the resulting inner sum: \(s\bmod\Delta J_q\)
is determined even if \(t\) shares factors with \(\Delta J_q\).
To separate the Fourier weight before Cauchy, use
\(j'=n_1-n_2\) and the identity
\[
 \frac{\widehat f(h/(C_0s))}{C_0s}=
 \int_0^{U_0} e(-hz)\int_{\mathbb R}
        \frac{|t|}{C_0}\widehat f(tv'/C_0)e(j'zv')\,dv'\,dz.
\]
This follows by inversion for a long-variable cutoff \(f\) supported
on a positive interval, taking \(U_0\) above its upper support endpoint
divided by \(\min(C_0s)\). In a fixed dyadic \(t\)-block the inner
density has a common integrable envelope from two integrations by parts.
Specifically the inner inverse transform equals \(f(C_0sz)\) for
either sign of \(t\). Detect \(j'\in tI_s\) by integrating
\(e(j'\omega)\sum_{k\in tI_s\cap\mathbb Z}e(-k\omega)\) on \([0,1]\),
where \(tI_s\) is the real interval with the induced endpoints.
The kernel has integral of its absolute value at most \(2+2\log(16V)\).

Write \(u,v_h\) for the classes of \(n_2,h\) just fixed. For fixed
outer data the inner sum has the form
\[
 I(u,v_h)=
 \sum_{\substack{n_2\equiv u\ (|t|\ell\Delta J_q)\\h\equiv v_h\ (\Delta J_q)}}
 \eta(h,n_2)\,
 e\left(at h\,\frac{\overline{\Delta q_1\ell_1 r_1'n_2}}
                        {q_2\ell_2 r_2'n_1}\right),
\]
with the unit restrictions of the inverse understood. More explicitly,
for fixed \(z,v',\omega\) and prescribed second short class
\(\delta_2\bmod\Delta\), set \(H_{\rm cut}=\mathfrak a^3Q^2R^2S'/M_b\).
The inner coefficient is
\[
 \eta(h,n)=\overline{\beta_n}\,1_{n\equiv\delta_2\ (\Delta)}
       1_{0<|h|\le H_{\rm cut}}\,
       e\big(-n(zv'+\omega)-hz\big).
\]
The factor \(\beta_{n_1}e(n_1(zv'+\omega))\), the interval kernel,
the density \(|t|\widehat f(tv'/C_0)/C_0\), the CRT corrections and
the modulus weights are outer coefficients. For the application of
Cauchy divide the two kernels by the common envelopes in
Appendix~\ref{app:exponents} and integrate the bound against those
envelopes. Apply Lemma~\ref{lem:class-lift}
at fixed small data and Fourier parameters, with
\begin{align*}
 g&=(t,q_1,q_2), & a_g&=|t|\ell, & b_g&=\Delta J_q,\\
 i&=(r_1',r_2',n_1), & z_i&=n_1\bmod a_g, & y_i&=(d,c)=(r_1',r_2'n_1).
\end{align*}
In fact the fixed class \(u\) determines \(s=(n_1-u)/t\bmod\Delta J_q\)
on compatible records, since changing \(u\) by \(a_g b_g\) changes
this quotient by a multiple of \(\Delta J_q\).
Any test on that residue and each CRT phase can therefore be included
in the outer coefficient, including by setting it to zero.
The inverse in \(T_{g,(d,c)}\) requires
\((\Delta q_1\ell_1 d n_2,q_2\ell_2 c)=1\); this depends on
\(c,d,n_2\). Its part involving \(n_2\) is exactly
\((n_2,q_2 r_2 n_1)=1\). Together with the prescribed unit class
modulo \(\Delta\) it imposes the second column's units and the
retained-pair condition. The first column's units away from \(s\)
depend only on the outer record.
The fixed short-variable residue and the conditions modulo \(\Delta\)
can be imposed on \(n_2\) or \(u\). All interval tests in \(n_1-n_2\)
have already been separated. For each \(d,c\), the only remaining
choice in the fiber is a divisor \(n_1\mid c\), after which
\(r_2'=c/n_1\); hence \(D_g\le\max_c\tau(c)\le\mathfrak b\).
The first factor in the lemma counts
\[
 \underbrace{Q^2R^2 V K}_{q_1,q_2,r_1,r_2,n_1,t}
 \ \underbrace{(\Delta J_q)^2}_{u,v_h}
 \ \le\ \mathfrak b^{10}Q^6R^2VK ,
\]
including dyadic constants and the stripped small data. For each
fixed \(q_i\) the number of labels and the individual label weights
are divisor powers bounded by \eqref{eq:point}; they are absorbed in
the small multipliers on Cauchy's inequality. In particular distinct labels
at the same outer record multiply the same inner sum; their outer
coefficients can be added first. In the first
factor \(K=V/S'\) bounds the range of \(|t|\) up to a constant.
Let \(\mathcal N\) be the lemma's unrestricted sum of squares
over \(g,c,d\) with the ranges of \(c,d\) majorized by the smooth
rectangle of Appendix~\ref{app:spectral}. Pull the divisor bound \(D_g\)
into the small multiplier. Squaring \(M_b/(Q^2R^2S')\) and multiplying by the
outer count gives \(Q^2KM_b^2V/(R^2S'^2)\) before the small factors.
With \(M_bV\le\mathfrak b x\) the resulting bound for the retained
nonzero Poisson contribution \(R_1\) is
\begin{equation}\label{eq:second-cauchy}
 |R_1|^2\le \mathfrak b^{100}
 \frac{Q^2K M_b x}{R^2 S'^2}\,\mathcal N .
\end{equation}
Inside the square, \(n,n'\) stay congruent modulo \(|t|\ell\Delta J_q\)
and \(h,h'\) modulo \(\Delta J_q\). Each such pair of pairs recovers one
choice of \(u,v_h\), so summing the opened square over classes has
multiplicity one. The zero determinant \(hn'=h'n\)
costs at most \(\mathfrak b^{40}KQ^2R^2 V^2 H_*\) after the outer
choices. To count proportional quadruples write \((n,n')=d(a',b')\)
with \((a',b')=1\); then \((h,h')=z(a',b')\). For
\(j=\max(a',b')\) there are at most \(2j\) primitive pairs,
\(2V/j\) choices for \(d\), and \(2H_*/j\) for nonzero signed \(z\).
Summing gives \(8VH_*(1+\log(2x))\).

For a nonzero determinant subtract the inverse phases for the two
short variables \(n,n'\) in the square. Modulo \(q_2\ell_2c\),
\(h\bar n-h'\bar n'=(hn'-h'n)\overline{nn'}\).
Hence the entries for \(e(w\overline{ud}/(v'c))\) are
\[
 (u,v',w,c,d)=
 (\Delta q_1\ell_1 nn',\,q_2\ell_2,\,at(hn'-h'n),\,r_2'n_1,\,r_1').
\]
The frequency \(w\) is the index \(n\) of Appendix~\ref{app:spectral}.
Up to small divisor factors the five lengths are \((QV^2,Q,KVH_*,RV,R)\).
In particular \(C^2/U=R^2/Q\) in the fixed-level estimate for \(G=26\).
To bound the squared coefficient norm, fix \(q_1nn',q_2\)
and the nonzero frequency \(w=at(hn'-h'n)\), including the fixed
rescalings. The choices of the factorization and of \(t\mid w\) are
divisor-bounded. A repeated representation satisfies
\((h_1-h_3)n'=(h_2-h_4)n\). For two zero differences there are at most
\(100(V^2/(|t|J_q)+V)(H_*^2/J_q+H_*)\) choices. Otherwise, after choosing
\(n,n',h_1,h_2\), there are at most \(8H_*(n,n')/V\) nonzero
differences. Use \(\sum_{n,n'\le2V}(n,n')\le4V^2(1+\log(2V))\).
After summing over \(t,q_1,q_2\), the norm squared is bounded by
\[
 \mathfrak b^{40}\left(Q^{-2}V^2H_*^2+KVH_*^3+V^2H_*+
       KVH_*^2Q^2\right)\le4\mathfrak b^{40} Q^{-2}V^2H_*^2.
\]
The last bound uses \(H_*\ge Q^2\) and \(Q^2H_*\le S'\),
as checked in Appendix~\ref{app:exponents} and Section~\ref{sec:classical}
for the respective rows. For \(G=145\) Section~\ref{sec:classical}
bounds the retained sum at these lengths. For \(G=26\) the fixed-level
bound in \eqref{eq:spectrum} gives per unit coefficient norm
\(\mathfrak a^8Q^2R V^{5/2}(R^2/Q)^{7/64}\), including the
Poisson zero. At the ideal lengths multiply this spectral bound by
the norm \(Q^{-1}VH_*\), then by the prefactor in
\eqref{eq:second-cauchy} and divide by \(R_*^2\). Using \(M_bV=x\),
the resulting squared relative bound has length factor
\[
    \frac{Q^3 K V^{1/2}H_*}{R}(R^2/Q)^{r_0}.
\]
The zero-determinant and spectral terms in \(|R_1|/R_*\) at the
natural cutoff are therefore
\[
 \frac{Q^3RV}{\sqrt{S'x}},\qquad
 \frac{Q^{5/2} R^{1/2}V^{5/4}}{\sqrt x}(R/\sqrt Q)^{7/64}.
\]
At the enlarged cutoff the \emph{squares} of the two terms are
\[
 Q^6K^2/V,\qquad
 (Q^5 K V^{1/2}/R)(R/\sqrt Q)^{7/32}.
\]
For example, multiplying the squared prefactor in \eqref{eq:second-cauchy}
by the zero-determinant count and dividing by \(R_*^2\) gives, at the
ideal lengths, \(Q^4K^2 H_*/V\). Substituting the natural cutoff
\(Q^2R^2S'/M_b\) and taking the square root gives
\(Q^3RV/\sqrt{S'x}\). At \(\theta=1/1600,\ \xi=l_0,\
\nu=1-3\sigma,\ \rho=b_*-s_0\) its exponent is
\(-2624999/10^{10}\). A further \(Q^{1/2}\) in the unsquared bound
would change this to \(+500001/10^{10}\). This is where the
compatible-class count matters. Appendix~\ref{app:exponents} accounts
for the remaining multipliers and the displacement of the lengths.
At the ideal lengths the table gives a power saving on both frequency
ranges, and even after the tabulated losses the retained part saves
\(x^{-\tau_{26}/4}\). For either row, extending to \(p>Z_0\) in the actual
square, Cauchy against the base-region second moment costs at most
\[
 100 R_* e^{\vx^{1/1000}/2}
 \left((Z_0-1)^{-1}+(S'/V)(2+\vx)^2\right)^{1/2}.
\]
Here \(S'/V\le2x^{-\tau_G}\). This, the corresponding reciprocal
tail, the small real phase and the discarded Fourier tail together
with the retained part fit the bound at \eqref{eq:analytic-scale}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:type-ii-box}]
Lemmas~\ref{lem:zero-ii} and~\ref{lem:nonzero-ii} bound the bracket
of the first Cauchy inequality by \(2R_*e^{-\vx^{1/16}/16}\).
Its squared prefactor is at most \(M_bS'e^{\vx^{1/1000}}\) and
\(M_bS'R_*\le(8Fx)^2\). Taking the square root proves the lemma
by \eqref{eq:analytic-scale}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:roots}]
By Lemmas~\ref{lem:type-i-box} and~\ref{lem:type-ii-box}, the two possible
interior-box errors are respectively \(xe^{-\vx^{1/30}/4}\) and
\(xe^{-\vx^{1/16}/40}\). Each estimate is uniform in the normalized factors
so that \eqref{eq:split} applies separately on each box.
The initial small modulus terms, replacement of the comparison term,
end bands and interior boxes have total relative bound
\begin{align*}
 &e^{-\epsilon_0 \vx/2}
 +(10^8x^{-1/32}\log(200Fx)+\vx^2/x)e^{\vx^{1/1000}}+x^{-1/2}\\
 &\qquad +e^{-\vx^{1/50}/2}+e^{-\vx^{1/100}/2}
 +e^{12\vx^{1/100}}\big(e^{-\vx^{1/30}/4}+e^{-\vx^{1/16}/40}\big)
 <e^{-\vx^{1/100}/4}.
\end{align*}
For example \(\vx^{1/30}/4,\vx^{1/16}/40>13\vx^{1/100}\) already at \(v_{26}\le v_G\).
\end{proof}

%% file: threshold.tex
\section{The common starting point}\label{sec:threshold}
Take \(G=26\) and \(k=k_{26}\).
By \(DW\le D^2 U^U\) and Lemma~\ref{lem:template},
\(\log(10^{100}DWk)<2^{3k^6}\). For every \(t\ge M_{26}^{1/4}\),
writing \(v=\log t\), we have
\begin{equation}\label{eq:scale}
 2^{k^8+4}\{\log(10^{100}DWk)+\log(2+v)\}\le v^{1/1000}.
\end{equation}
Here \(v\ge v_{26}=2^{1024k^8-3}\), and at \(v_{26}\) the left side
is below \(2^{k^8+3k^6+6}<v_{26}^{1/1000}\).
Both terms divided by \(v^{1/1000}\) decrease thereafter.
For \(M\ge M_{26}\) one has \(D\le\sqrt M\), so \(N=SM/D\ge\sqrt M\).
The two endpoints of each prime interval lie in \([N,40DN]\), and
the product scale inside any retained box is at least
\(x\exp[-2(\log x)^{1/50}]\ge\sqrt x\ge M_{26}^{1/4}\).
Thus \eqref{eq:scale} applies at every use, including the short boxes.

For either endpoint \(x=1+cA_jN\), \(c\in\{6.997,6.999\}\), apply
\eqref{eq:scale} at \(t=\sqrt x\). Since \(F=A_jW\le DW\), this gives
\eqref{eq:analytic-scale} with \(w_x=\frac12\log x\). All prime divisors
of the slopes and their differences divide \(W\), by Section~\ref{sec:sieve}.
Also \(A_i\le D\le W\): by Bertrand's postulate each interval
\((2^j,2^{j+1}]\), \(1\le j<2k^6\), supplies a distinct prime
in \(W\). Hence \(\log_2 W\ge\sum_{1\le j<2k^6}j>k^{10}\).
This checks every data hypothesis of Theorem~\ref{thm:roots}.
The auxiliary moduli in the pair moment satisfy
\(q\le N^{2\delta}\le x^{1/1600}\), and Lemma~\ref{lem:rosser-split}
applies at \(x^{27/50}\).

Return to \(\vN=\log N\). There are at most \(2\vN\) auxiliary dyadic
blocks, including \(q=1\). Apply Theorem~\ref{thm:roots} in each block
at both endpoints to the weight divided by \(\mathcal A\).
Multiplying back by \(\mathcal A\) gives a pair-moment error at most
\[
 160DN\vN(100\vN)^{4B_0}e^{-\vN^{1/100}/4}<E/4.
\]
The logarithm of \(640\cdot10^8DW k^{4k}\vN^{k+1}(100\vN)^{4B_0}\)
is at most \(\vN^{1/1000}\) by \eqref{eq:scale}. The overlap contribution
from Section~\ref{sec:sieve} costs less than \(E/10\) since
\(y=\exp(\vN^{1/3})\), and multiplying the auxiliary mass error \(E/100\)
by the sieve model sum costs less than \(3E/100\).
Together with the integral and local-factor estimates this gives
\eqref{eq:moments}. Proposition~\ref{prop:mom} now gives an integer
hitting eight groups and Lemma~\ref{lem:eight} supplies the two excluded
denominators. This proves Theorem~\ref{thm:main}.

For comparison, with the template fixed, a bound \(O_A(x/(\log x)^A)\)
in \eqref{eq:root} for each \(A\) would suffice for the pair discrepancy
as \(M\to\infty\): summing the two endpoints and the Fourier masses
costs \(O_k((\log N)^{4B_0+1})\), and \(A>k+4B_0+2\) gives \(o(E)\).
The ordinary Bombieri--Vinogradov estimate treats the sub-square-root
blocks. An argument using it and Siegel--Walfisz in place of
\eqref{eq:zf} would also need this logarithmic saving on the
root-labelled blocks above the square root, including the rough
character sums used in \eqref{eq:ratio}. The explicit estimates
above give a numerical starting point for both ranges.

%% file: classical.tex
\section{The 145-group theorem with the classical spectral gap}\label{sec:classical}
We prove Theorem~\ref{thm:classical} with the second row of
Table~\ref{tab:routes}. Write \(k=k_{145}\), \(b=673/1250\),
\(\tau_{145}=10^{-7}\). The pair sieve needs main level
\(N^{b_s+4\delta^2}<N^b\) and auxiliary moduli \(q\le N^{2\delta}\).
We first prove the classical box estimates under \eqref{eq:analytic-scale},
then specialize Theorem~\ref{thm:roots} to the denominator interval.
The graph now requires forty occupied groups. The advantage of its
ratio \(145/39\) is that the necessary main level lies within reach
of the classical estimate for complete Kloosterman sums.

\paragraph{The two complete sums.}
Reserve \(V\) for the short bilinear variable. Write the five lengths
\((U,V,T',C,D)\) of Appendix~\ref{app:spectral} as
\((U,V',W',C,D')\) here, in the complete sum
\[
 \sum_{u,v,w}B_{uvw}\sum_{(ud,vc)=1}
 \phi(c/C)\phi(d/D')\,e(w\overline{ud}/(vc)).
\]
Here \(u,v\) are in dyadic intervals, \(1\le |w|\le W'\) and signs
are separated. The squared length factor in the corrected form of
Deshouillers--Iwaniec's Theorem~12 \cite{DI,BFI} is
\begin{equation}\label{eq:classical-K}
 \mathcal K^2=CV'(UV'+W')(C+D'U)
       +C^2D'V'\sqrt{(UV'+W')U}+D'^2W'U .
\end{equation}
Appendix~\ref{app:interval} gives the effective spectral estimate on
our two rectangles, including its absolute constant. The reduction to
these rectangles precedes the use of a spectral gap. Type I freezes
the auxiliary root before squaring. Type II freezes the two roots on
the compatible records of Lemma~\ref{lem:class-lift}. Consequently both
rectangles have arbitrary coefficients in the three indices \(u,v,w\)
and only the displayed coprimality in the two free indices \(c,d\).

Write \(Q=x^\theta,\ RS'=x^\xi,\ R=x^\rho,\ S'=x^s\).
For \(\theta+\xi<1/2-\tau_{145}\) use the small-modulus estimate of
Section~\ref{sec:dispersion} with \(\epsilon_0=\tau_{145}/2\). On the remaining
blocks put
\[
 0\le\theta\le 2\delta,\quad 1/2-\theta-\tau_{145}\le\xi\le b,\qquad
 \sigma=0.2917+0.416(\xi-1/2+\theta+\tau_{145}).
\]
The grouping lemma \cite[Lemma 2.3]{Zheng} requires \(7/24<\sigma<1/3\).
Here the stronger \(\sigma<4/13\) gives \(\nu\ge1-3\sigma>1/13\)
in Type II. The longest of the at most eight short factors then has
length at least \(V^{1/8}/2\ge x^{1/128}\) at our scale, as used in
Lemma~\ref{lem:short-ratios}. In Type I let \(M_b=x^m,\ m\ge\sigma\) and
\(s_0=\sigma-3\theta-\tau_{145}\). In Type II let \(V=x^\nu,\ M_bV=x\),
\(1-3\sigma\le\nu\le1/4\), and \(s_0=\nu-\tau_{145}\). In either case
\(\xi-s_0\le\rho\le b-s_0,\ s=\xi-\rho\) at the ideal lengths.

In Type I set \(H=QRS'/M_b\). The rectangle has lengths
\((Q,R^2,RH,S',x/M_b)\). The first Cauchy factor
\(xQM_b/(R^2S')\) times the coefficient norm \(RH/\sqrt Q\)
is \(xQ^{3/2}\); for \(H<Q\) the outer count gains \(H/Q\)
while the norm costs \(\sqrt{Q/H}\). Thus \(Q^3\mathcal K^2/x^2\)
bounds the fourth power of the relative error up to the losses below.
Since \(RH\le QR^2\), its four monomials and exponent bounds are
\[
\begin{array}{c|cccc}
 &Q^4R^4S'^2/x^2&Q^5R^4S'/(xM_b)&Q^4R^3S'^2/(xM_b)&Q^5R^2S'/M_b^3\\
 \hline
 \log_x &\le-0.46&\le-0.051&\le-0.000136&\le-0.128 .
\end{array}
\]
The zero determinant contributes \((Q^3S'/M_b)^{1/2}\le x^{-\tau_{145}/2}\)
to the relative error itself.

For Type II the five lengths and the truncation are
\[
 (U,V',W',C,D')=(QV^2,Q,KVH,RV,R),\qquad
 H=\max(Q^2R^2S'/M_b,Q^2),\quad K=V/S'.
\]
The inequalities
\(Q^4\le S'\), \(Q^4R^2V\le x\) give \(Q^2H\le S'\), so
\(W'\le UV'\). Equation~\eqref{eq:classical-K} gives
\(\mathcal K^2\ll Q^4R^2V^5+Q^{5/2}R^3V^4\), including the
corrected last term. The coefficient norm is bounded by \(Q^{-1}VH\)
up to the divisor losses of Section~\ref{sec:dispersion}. Insert each
square root into \eqref{eq:second-cauchy} and divide by
\(R_*^2=(M_bV^2/S')^2\). The zero determinant and the two spectral
terms in \(|R_1|^2/R_*^2\) are bounded, respectively, by the monomials
\[
 Q^4K^2H/V,\qquad Q^3KV^{1/2}H/R,\qquad Q^{9/4}KH/R^{1/2}.
\]
For \(H=Q^2R^2S'/M_b\), their square roots have exponents at most
\(-0.000080,-0.043,-0.0336\). For \(H=Q^2\), the three exponents
before taking square roots are at most \(-0.048,-0.124,-0.105\).
All these comparisons use affine inequalities: substitute \(s=\xi-\rho\),
take the two endpoints in \(\rho\), then in \(m\) or \(\nu\), then in
\(\xi,\theta\). For \(m\) use the retained range \(m\le\theta+\xi\).
The same vertex enumeration is included in \texttt{anc/exponents.py}.
The Lean formalization proves these inequalities on the whole real
parameter domain in
\href{https://github.com/Galuisss/erdos-287-lean/blob/main/Erdos287/ClassicalDI/Certificates.lean}{\texttt{Certificates.lean}}.

\paragraph{The two box estimates.}
Assume \eqref{eq:analytic-scale} with \(G=145\) and write
\(C_{\rm sp}=C_{145}\). Then \(x\ge M_{145}^{1/4}\), the lower
endpoint in the quantitative rectangle estimate of Appendix~\ref{app:interval}.
The spectral estimate costs at most \(C_{\rm sp}\)
and \(x^{30d+10\cdot10^{-18}}\) on a squared complete sum, with
\(d=10^{-15}\) (Appendix~\ref{app:interval}). The Fourier truncations,
length displacements and divisor factors of Appendix~\ref{app:exponents}
are covered by \(x^{1000d+150\cdot10^{-18}}\) on the relative errors:
the completion length changes by at most \(x^d\), the length monomials
have absolute degree below 30, and the level-divisor and logarithmic
factors are bounded by \eqref{eq:point} and \eqref{eq:analytic-scale}.
Even charging these factors before taking roots,
\(\log C_{\rm sp}/\log x\le10^{-12}\) and the total exponent loss is
less than \(\tau_{145}/4\). The smallest unsquared margin above is \(\tau_{145}/2\).

For \(k=k_{145}\) the divisor bounds \eqref{eq:divbudget}
and \eqref{eq:point} follow from \eqref{eq:analytic-scale} by the same
prime split with \(z=10^{-25}k^{-4}\). The order
\(2B_0+100+\lceil\log_2 k\rceil\) remains below \(3\cdot10^{18}\).
For Type II the ideal exponents give \(\nu>1/13,\ s>1/26\) and
\(QRS'\le x^{0.538402}\). Since \(S'\le2Vx^{-\tau_{145}}\)
and \(g\le\exp(4\vx^{1/16})\),
\eqref{eq:analytic-scale} gives \(Fgs\le Ve^{-3\sqrt{\vx}}\) as required by
\eqref{eq:ratio}. Also \(M_bV=x\) and \(\nu\le1/4\) give
\(M_b\ge x^{3/4}\) at the ideal lengths. These margins allow the
mixed-term Poisson comparison of Lemma~\ref{lem:zero-ii} on the actual
blocks. Combining the saving \(x^{-\tau_{145}/4}\) with the smoothing
strips in Type I and the zero-frequency and truncation errors in Type II
gives the two box bounds \(xe^{-\vx^{1/30}/4}\) and
\(xe^{-\vx^{1/16}/40}\). This supplies the estimates used in the
proof of Theorem~\ref{thm:roots} for \(G=145\).

\paragraph{Application to the denominator interval.}
For \(M\ge M_{145}\), \(D\le\sqrt M\) by Lemma~\ref{lem:template}.
Thus \(N=SM/D\ge\sqrt M\); the two endpoints \(x=1+c_\pm A_jN\)
are in \([N,40DN]\), and their square roots are at least \(M^{1/4}\).
For \(t\ge M^{1/4},\ v=\log t\),
\begin{equation}\label{eq:class-scale}
 2^{k^8+4}\bigl[\log(10^{100}DWk)+\log C_{\rm sp}+\log(2+v)\bigr]
 \le v^{1/1000}.
\end{equation}
Indeed \(v\ge v_c=2^{4096k^{10}-3}\), and
\(DW\le D^2(2^{2k^6})^{2^{2k^6}}\). At \(v_c\) each term in brackets
is below \(2^{3k^6}\) and \((4096k^{10}-3)/1000>k^8+3k^6+6\).
The ratios to \(v^{1/1000}\) decrease thereafter.

Apply \eqref{eq:class-scale} at \(t=\sqrt{x}\). We obtain
\eqref{eq:analytic-scale} with \(F=A_jW\le DW\) and \(v_G=v_c\).
The bad primes divide \(W\) and \(A_i\le D\le W\) by the template
argument of Section~\ref{sec:threshold}, which uses only
\(U=2^{2k^6}\) and \(\log_2 D<k^{10}\). Lemma~\ref{lem:rosser-split}
supplies \eqref{eq:split} at \(x^{673/1250}\), and
\(q\le N^{2\delta}\le x^{2\delta}\). Thus Theorem~\ref{thm:roots}
applies for \(G=145\) at both endpoints.
The two endpoints, auxiliary dyadic blocks and Rosser
weight normalization thus cost at most
\[
 1000DN\vN(100\vN)^{4B_0}\exp[-\vN^{1/100}/4]<E/4 .
\]
For the last inequality apply \eqref{eq:class-scale} at \(t=N\)
with \(E=N/(10^8Wk^{4k}\vN^k)\). The local factors, overlap errors
and individual prime moments now give \eqref{eq:moments} as in
Sections~\ref{sec:sieve} and~\ref{sec:threshold}.
Proposition~\ref{prop:mom} gives forty hit groups and
Lemma~\ref{lem:eight} gives the required gap. This proves
Theorem~\ref{thm:classical}.

The Lean files in \path{Erdos287/ClassicalDI} define \(M_{145}\) in
\texttt{Parameters.lean}, state the theorem in \texttt{Goal.lean}
and prove it in \texttt{Main.lean}.
The final axiom audit for \texttt{Erdos287.erdos\_287\_large}
reports \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

%% file: spectral.tex
\section{The complete Kloosterman sum}\label{app:spectral}
Write \(r_0=7/64,\ \beta=2r_0,\ \alpha=1/16\). For an exceptional
cuspidal eigenfunction the spectral parameter is \(ir_f\) with
\(0<r_f\le r_0\): Kim--Sarnak \cite[Appendix 2, p.~176]{KS}
give \(\lambda_1\ge975/4096=1/4-(7/64)^2\).
Use the Fourier normalization of Deshouillers--Iwaniec
\cite[(1.15)]{DI} and area \(dx\,dy/y^2\). For coefficients supported
in \([P,2P]\) write \(A_f=\sum_n a_n\rho_f(n)\). When decomposing
a sum, assign a shared endpoint to just one block; \(P=1\) thus also
covers the first Fourier coefficient.

\paragraph{Fixed level.}
At infinity for level \(l\), or at \(1/v\) when \(l=uv,(u,v)=1\),
\begin{equation}\label{eq:fixed}
 \sum_{\rm exc}\max(1,l/P)^{2r_f}|A_f|^2
 \le10^8(1+P/l)\|a\|_2^2 .
\end{equation}
The width-one strip \(y\ge b\) over infinity has multiplicity
at most \(1+\pi/(lb)\) on the quotient. Map the primitive bottom
row \((c,d)\) of a translate to \(((cx+d)/\sqrt y,c\sqrt y)\).
The vectors for images above height \(b\) have norm at most \(1/\sqrt b\).
Their nonzero determinants are multiples of \(l\), so their projective
angles are separated by at least \(lb\). At \(1/v\) use the
Atkin--Lehner matrix \(u^{-1/2}\left(\begin{smallmatrix}u&b'\\uv&ud'\end{smallmatrix}\right)\)
with \(ud'-vb'=1\). It normalizes the group and preserves multiplicity.

Put \(u_0=\min(1/100,P/l)\), and average on \([u_0,2u_0]\)
with measure \(ds/(s\log2)\). The average \(A(r)\) of \(K_r(2\pi s)\)
is at least \(u_0^{-r}/250\): in the integral representation integrate
over \([\log(1/(10u_0)),1+\log(1/(10u_0))]\).
For a finite sum \(G=\sum b_f f\) of orthonormal eigenfunctions let
\(G_n(y)=\int_0^1G(x+iy)e(-nx)\,dx\). Its \(n\)-th coefficient is
\(G_n(y)=\sqrt y\sum_f b_f\rho_f(n)K_{r_f}(2\pi n y)\).
Jensen's inequality in \(s=ny\) gives
\[
 \left|\sum_f b_f\rho_f(n)A(r_f)\right|^2
 \le\frac1{\log2}\int_{u_0/n}^{2u_0/n}|G_n(y)|^2\,\frac{dy}{y^2}.
\]
Enlarge each integral to \(y\ge u_0/(2P)\) before summing over \(n\).
Parseval in \(x\) bounds the sum by the integral of \(|G|^2\)
on that strip divided by \(\log 2\). The multiplicity bound and
\(\|G\|_2^2=\sum|b_f|^2\) give
\[
\sum_{P\le n\le2P}\left|\sum b_f\rho_f(n)A(r_f)\right|^2
 \le (1+2\pi P/(lu_0))\sum|b_f|^2/\log2.
\]
Duality gives \eqref{eq:fixed}.

In the same normalization the real cuspidal and continuous spectral
sums up to \(T\ge1\), with the weights in \cite[(1.29)--(1.30)]{DI},
are bounded by \(e^{300000}(1+T)^2(1+P/l)\|a\|_2^2\).
For \(|t|\le10\) use \(u_0=10^4\); the average of \(K_{it}(2\pi s)\)
exceeds \(e^{-130000}\). In its cosine integral the part \(0\le v'
\le(2\pi s)^{-1/2}\) contributes at least \(e^{-2\pi s-1}/(2\sqrt{2\pi s})\);
the part through \(1/10\) is nonnegative and the remaining absolute
integral is at most \(10e^{-2\pi s(1+1/200)}/(2\pi s)\).
For larger \(t\), use unit intervals centered at \(t_*\), \(u_0=10^{-3}\),
and insert \((s/u_0)^{it_*}\). The two leading terms in \(K_{it}(2\pi s)\)
are \(\Gamma(it)(\pi s)^{-it}/2\) and its conjugate, with relative
series errors below \(10^{-4}\). The matching frequency has average
of absolute value above \(0.9\), and its opposite below \(0.15\).
Use \(\cosh(\pi t)|\Gamma(it)|^2=\pi\coth(\pi t)/t\) and sum over
the intervals. The argument applies to continuous spectral wave
packets by Plancherel in measure \(dt/(4\pi)\); the normalized
Eisenstein coefficient here is \(2n^{it}\varphi_{\mathfrak c\mathfrak a n}
(1/2+it)\) up to phase, by \cite[(1.17)]{DI}.
In holomorphic weight \(j\ge2\) the bound for (1.28) of that paper
is \(1000j(1+P/l)\|a\|_2^2\). Integrate \(y^j|f|^2\) above
\(1/(8\pi P)\) and use \(\int_1^\infty e^{-t}t^{j-2}\,dt\ge e^{-1}(j-2)!\).

\paragraph{Two changes of level.}
Let \(E(L,Y,P;a)=\sum_{L\le l\le2L}\sum_{\rm exc}Y^{2r_f}|A_f|^2\)
at infinity, and \(a_t(n)=a_n n^{it}\). In the normalization \(Y^{2r_f}\) used here,
Deshouillers--Iwaniec \cite[Theorem 5]{DI} concerns a single level.
Their Theorem 6 averages over levels for a level-independent sequence
and gives the range \(Y\le(L/P)^2\) when \(1\le P\le L\), up to
\((LP)^\varepsilon\) in the bound. Theorem 7 gives \(Y\le L^2/P\)
for the unweighted initial segment. The first column after Fourier
separation below is twisted by \(n^{it}\), with an integral over \(t\).
We use a bound uniform in the coefficient vector.

For general coefficients Lichtman's level recurrence gives the range
\[
 Y\le\min\big((L/P)^{1/\beta},L^2/P\big)
\]
with a loss \(\ll_\varepsilon (LP)^\varepsilon\) \cite[Section 9]{Licht}.
For \(P=L^z,\ 0\le z\le375/512\) our choice
\(Y=L^{2-\alpha}/P\) lies in this range: the first inequality reduces
to \(z+\beta(2-\alpha-z)\le1\), whose left side is at most
\(16319/16384\). Pascadi's large sieve \cite{PascSpec} gives additional
savings for sequences with sparse Fourier transforms at fixed level.
Our use of the recurrence supplies explicit constants and a logarithmic
loss in the range needed for Theorem~\ref{thm:roots}.

\begin{lemma}[One change of level]\label{lem:one-switch}
If \(C_0=PY/L\ge1\) and \(L,Y,P\ge1\), then
\begin{align}
 E(L,Y,P;a)&\le e^{10^6}(1+\log(2Y))\big[(L+P+C_0)\|a\|^2
  +\sup_{0\le i\le17,\ t\in\mathbb R}E(2^iC_0,Y,P;a_t)\big].
 \label{eq:switch}
\end{align}
Here \(i\) is integral.
\end{lemma}
\begin{proof}
Convolve 16 uniform densities on \([-1/100,1/100]\) to obtain \(p\).
Use the tests
\[
 \phi_Y(x)=p(\log(1000Yx)),\qquad w=1_{[-1/2,3/2]}*p .
\]
Apply the same-sign trace formula
\cite[Theorem 1, (1.19), p.~228]{DI} with \(w(\log(l/L))\).
In this form the sum over positive geometric moduli equals the sum of
the holomorphic, Maass and Eisenstein contributions, also for \(m=n\).
We use this same identity at the exchanged level below.
On the exceptional spectrum
the transform of \(\phi_Y\) has one sign and magnitude at least
\(Y^{2r}/16\). In fact for \(|z|\le1/4\) factor
\(J_z(x)=(x/2)^z(1+R_z)/\Gamma(1+z)\); the power series gives
\(|R_z|+|\partial_zR_z|/3\le2x^2\) and
\(-\partial_z\log J_z(x)\ge\frac12\log(2/x)\) on the support.
Integrate from \(-2r\) to \(2r\) and use the denominator
\(\sin(\pi r)\) in the same-sign transform.

For a test \(g\) supported on \(e^{-10}\le Yx\le e^{10}\),
\(x\le1/100\), put \(\mathcal D(g)=\sum_{j=0}^6\|(x\partial_x)^jg\|_{L^1(dx/x)}\).
The nonholomorphic transforms in \cite[(1.21)--(1.23)]{DI}
are bounded by \(e^{200}(1+\log(2Y))\mathcal D(g)\) times
\((1+|t|)^{-4}\) on the real axis or \(Y^{2r}\) at \(ir\).
The holomorphic transform costs \(2\mathcal D(g)(1/100)^{j-1}/(j-1)!\).
These follow by expanding the Bessel functions of order \(\pm2it\):
in the leading oscillation integrate four times by parts
and use \(\sum_{m\ge0}(1+2m)^4/(m!)^2<10^4\) for the remaining series.
For \(|t|\le1\) take the difference of the two orders by integration
in the order, which costs \(12+\log(2Y)\). The reciprocal gamma
function and its first derivative on \(|z|\le2.3\), evaluated at \(1+z\),
are bounded by \(e^{50}\) by the Euler product and Cauchy's formula.

On the geometric side the modulus is \(lc\), with argument
\(x=4\pi\sqrt{mn}/(lc)\); the support forces \(C_0<c<10^5C_0\).
To see the second trace formula, put \(x_{lc}=4\pi\sqrt{mn}/(lc)\).
For each \(c\) in this range the part of the geometric side before
Fourier inversion, for fixed \(m,n\), is
\[
 \sum_{l\ge1}\frac{S(m,n;cl)}{cl}\,
      \phi_Y(x_{lc})\,w(\log(l/L)).
\]
At Fourier frequency \(t\), substitute
\((l/L)^{it}=(4\pi/(cL))^{it}m^{it/2}n^{it/2}x_{lc}^{-it}\).
The moduli \(cl\) are exactly the moduli at the cusp infinity for
\(\Gamma_0(c)\). Its test is \(\phi_Y(x)(Yx)^{-it}\), up to a
scalar of modulus one. In \(\bar a_m a_n\) the two sequences
are now \(a_{-t/2}\) and \(a_{t/2}\), both independent of \(c\).
Split \(c\) dyadically,
use Cauchy for the two sequences, and bound the regular spectrum
on both applications by the fixed-level estimate.
The new test \(\phi_Y(x)(Yx)^{-it}\) has
\(\mathcal D\le10^{16}(1+|t|)^6\).
The absolute Fourier integral of \(w\) against this last polynomial
weight without \(10^{16}\) is below \(10^{30}\), using
\(\|w\|_1\le2,\ \|w^{(12)}\|_1\le2\cdot100^{12}\).
Including the at most 17 dyadic blocks yields \eqref{eq:switch}.
\end{proof}

\begin{lemma}[Two changes of level]\label{lem:two-switch}
For \(L\ge1,\ 1\le P\le L^{375/512}\) and every sequence supported
on \([P,2P]\),
\[
 E(L,L^{2-\alpha}/P,P;a)
 \le e^{4\cdot10^6}(1+\log(2L))^2L\|a\|_2^2 .
\]
\end{lemma}
\begin{proof}
Take \(Y_1=L^{2-\beta}/P\), \(P\le L^{1-\beta}\). The new blocks
start at \(L'=2^iL^{1-\beta}\), \(0\le i\le17\). At level \(l\ge L'\)
one has \(l/P\ge1\) and \(Y_1/(l/P)\le L\). Thus \eqref{eq:fixed}
gives
\[
 E(L',Y_1,P;a_t)\le 10^9L'\max(1,Y_1P/L')^\beta\|a\|^2
             \le 2^{17}10^9 L^{1-\beta}L^\beta\|a\|^2 .
\]
This proves a one-switch estimate of \(e^{1.1\cdot10^6}(1+\log(2L))L\|a\|^2\).
Take next \(Y_2=L^{2-\alpha}/P\) and \(P\le L^{(1-\alpha)(1-\beta)}\).
The new levels have \(L'\ge L^{1-\alpha}\), so the one-switch estimate
applies there. Raising its weight to \(Y_2\) costs at most
\(L^{\beta(\beta+(1-\beta)\alpha)}\) by \(2r_f\le\beta\).
The inequality \(L'\ge L^{1-\alpha}\) gives
\(Y_2/((L')^{2-\beta}/P)\le L^{\beta+(1-\beta)\alpha}\).
Multiplying its \(\beta\)-th power by \(L'\le2^{17}L^{1-\alpha}\)
gives exponent \(1-\alpha+\beta(\beta+(1-\beta)\alpha)=1-65/16384\).
The first application requires \(P\le (L')^{1-\beta}\), which is
ensured by \(P\le L^{(1-\alpha)(1-\beta)}=L^{375/512}\).
Inserting the one-switch constant and the dyadic factor \(2^{17}\)
in \eqref{eq:switch} gives the stated constant.
\end{proof}

\paragraph{Completion.}
For the complete sum of \(B_{uv'n}e(n\overline{ud}/(v'c))\), list
the indices in the order \((u,v',n,c,d)\) and their lengths as
\((U,V,T',C,D)\). Here \(u\sim U,\ v'\sim V,\ 1\le |n|\le2T'\),
\(c\asymp C,\ d\asymp D\) and \((ud,v'c)=1\).
We estimate the sum with weight \(\phi(c/C)\phi(d/D)\), where \(\phi(t)=
\upsilon(2-2t)\upsilon(t-4)\) with \(m_0\) in the cutoff replaced by \(10^{20}\).
Completion in \(d\) gives
\(\phi(c/C)D/(v'c)\sum_h\widehat\phi(hD/(v'c))S(h,n\bar u;v'c)\).
The Ramanujan sum at \(h=0\) has squared contribution at most
\(40000D^2UT'(1+\log(2V))^3(1+\log(2T'))^3\|B\|^2\).
The Ramanujan sum is at most \((n,v')(n,c)\) in absolute value,
\(\sum_{c\asymp C}(n,c)/c\le10\tau(n)\), and on squaring use
\((n,v')^2\le\sum_{r\mid(n,v')}r^2\) and \(\sum_{n\le t}\tau(n)^2\le t(1+\log t)^3\).
This is the zero-frequency term in the corrected form of the
Deshouillers--Iwaniec estimate \cite{BFI}.

Write \(L=UV,\ P_0=VC/D\), and separate \(|h|\sim P,\ |n|\sim T\)
and the signs. Put \(Y=CV\sqrt U/\sqrt{PT}\). For \(Y\ge10^7\) a block
is bounded by
\begin{align}
 e^{10^7}(1+\log(2Y))(1+\log(2L))DU\sqrt{VP}\,\|B\|
 \sqrt{(1+P/L)(1+T/L)}\min(1,(P_0/P)^2)\,G,\label{eq:spectrum}\\[-3pt]
 G_{\rm fix}=\max(1,(C^2/U)^{r_0}),\qquad
 G_{\rm av}=\sqrt{\max_{L\le l\le4L}\tau(l)}
                 \max(1,(C^2V/L^{2-\alpha})^{r_0}).\notag
\end{align}
Use \(G_{\rm fix}\) throughout, or \(G_{\rm av}\) for \(P\le L^{375/512}\).
To see the normalization, put \(k'=v'c\) and \(\gamma=k'\sqrt u\).
In the convention \(S(i,j;k')=\sum_{d\bmod k'}^*e((i\bar d+jd)/k')\),
multiplying the summation variable by the unit \(u\) transfers
\(\bar u\) between the two arguments. Thus \cite[(1.6)]{DI} gives
\[
 \frac{D}{k'} S(h,n\bar u;k')
 =D\sqrt u\,e(-n\overline{v'}/u)
       \frac{S_{\infty,1/v'}(h,n;\gamma)}{\gamma}.
\]
Here \(\overline{v'}\) is taken modulo \(u\), with phase one for \(u=1\).
The scaling matrix used in \cite[(1.6)]{DI} differs from the one used
for \eqref{eq:fixed} by a horizontal translation, so each Fourier
coefficient changes by a phase. Simultaneously negating \(h,n\) leaves
the classical sum unchanged by \(d\mapsto-d\). It therefore suffices to
take \(h>0\) and either sign of \(n\), using respectively (1.19) or
(1.20) of \cite{DI}. The cusp phase is independent of \(c,h\) and is
absorbed in the coefficient of the signed \(n\). Invert smooth cutoffs
in \(\log(|h|/P),\log(|n|/T)\) so that the two spectral columns have
norms at most \(\sqrt{2P},\|B_{uv',\cdot}\|\). In trace variable
\(y=4\pi\sqrt{|hn|}/(v'c\sqrt u)\) the argument of \(\phi\) becomes
\(b=4\pi e^{(z+z')/2}/((v'/V)\sqrt{u/U}\,Yy)\).
The test to transform in \(z,z'\) is
\(w(z)w(z')\phi(b)\widehat\phi(\pm DPe^z/(v'Cb))\).
Applying \(1-\partial^2\) in each of these variables and up to six
logarithmic \(y\)-derivatives bounds \(\mathcal D\) of the transformed
test by \(e^{10^6}\min(1,(P_0/P)^2)/((1+s^2)(1+t^2))\).
Here \(1/2\le b\le5\), and \(\|\phi^{(j)}\|_\infty\le(16(10^{20}+1))^j\);
for \(j\le10\) integrate each term \(t^j\widehat{v^j\phi(v)}(t)\)
by parts \(j+2\) times for \(|t|>1\).

Apply the fixed-level bounds to the real and holomorphic spectra.
At \(ir_f\) assign \(\max(1,L/T)^{r_f}\) to the second column.
Using \eqref{eq:fixed} on the first as well leaves
\(\max(1,Y^2 PT/L^2)^{r_0}=G_{\rm fix}\).
For the averaged estimate put \(Y_1=L^{2-\alpha}/P,\ Y_2=\max(1,L/T)\)
and \(F_L=\max_{L\le l\le4L}\tau(l)\). After Fourier inversion write
\(A_f\) for the infinity column with coefficients \(a_h=(h/P)^{is}\)
on the block, and \(B_f\) for the \(1/v'\) column with coefficients
\(b_{uv'n}=B_{uv'n}(|n|/T)^{it}e(-n\overline{v'}/u)\), with conjugations
as required by the sign. Take the uniform bound for the transformed
test at each level. Cauchy over \((u,v',f)\) then uses the two sums
\begin{align*}
 \sum_{u,v'}\sum_{\rm exc}Y_1^{2r_f}|A_f|^2
 &\le F_L\{E(L,Y_1,P;a)+E(2L,Y_1,P;a)\}\\
 &\le 3e^{4\cdot10^6}(1+\log(4L))^2 F_L L\|a\|_2^2,\\
 \sum_{u,v'}\sum_{\rm exc}Y_2^{2r_f}|B_f|^2
 &\le 10^8(1+T/L)\sum_{u,v'}\|b_{uv',\cdot}\|_2^2 .
\end{align*}
The first line uses level independence of \(a\) and the at most
\(\tau(l)\) factorizations \(uv'=l\). In the block beginning at \(2L\)
one may increase \(Y_1\) to \((2L)^{2-\alpha}/P\) before applying
Lemma~\ref{lem:two-switch}. The second line uses \eqref{eq:fixed}
separately at each cusp. Since \(Y_1Y_2\ge L^{3-\alpha}/(PT)\),
the residual factor from the exceptional transform is at most
\(\max(1,Y^2PT/L^{3-\alpha})^{r_0}
 =\max(1,C^2V/L^{2-\alpha})^{r_0}\).
The factor \(1/\cos(\pi r_f)\) in (1.19)--(1.20) is below two.
Finally \(\|a\|_2^2\le2P\) and \(\sum\|b_{uv',\cdot}\|_2^2=\|B\|_2^2\)
on the block. The two square roots give \(\sqrt{LP}\) before the
factor \(D\sqrt U\) from completion; their product is \(DU\sqrt{VP}\).
The omitted \(|h|>10(x^3)^{10^{-18}}\max(1,P_0)\) contribute at most
\((x^3)^{-90}\|B\|\), by \(10^{20}\) integrations by parts and the
trivial bound \(v'c\) for the Kloosterman sum.

%% file: exponents.tex
\section{Block lengths and losses}\label{app:exponents}
Table~\ref{tab:losses} locates the truncation errors and the factors
charged against the block savings. In the 145-group row \(d=10^{-15}\).
\begin{table}[htbp]
\centering\small
\caption{Error bounds at the stages where they are used}\label{tab:losses}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Bound & Where it enters\\
\midrule
First Poisson tail, Type I & \(x^{-100}\) per configuration
 & Lemma~\ref{lem:type-i-box}, \(<x^{10}\) weighted terms\\
Second Poisson tail, 26 groups & \((x^3)^{-90}\|B\|_2\)
 & Appendix~\ref{app:spectral}, after completion\\
Type II class and divisor counts & \(\mathfrak b^{100}\)
 & squared prefactor in \eqref{eq:second-cauchy}\\
Cutoffs and length shifts, 26 groups & \(\mathfrak a^{30}\mathfrak a^{120}\)
 & relative box error in Appendix~\ref{app:exponents}\\
Classical spectrum, 145 groups & \(C_{145}x^{30d+10\cdot10^{-18}}\)
 & squared complete sum in Appendix~\ref{app:interval}\\
Interior boxes and Fourier integrals & \(\exp(12v_x^{1/100})\)
 & final sum in Theorem~\ref{thm:roots}\\
\bottomrule
\end{tabular}
\end{table}

For the 26-group row the following table gives the exponent checks
for \eqref{eq:vertices}. Each exponent in
the table is affine in an inner variable when the outer variables are
fixed. The endpoints for each variable are affine functions of the
outer variables. It is therefore enough to check the two values
\(\theta=0,1/1600\), then \(\xi=l_0,27/50\), then the endpoints
of \(m\) or \(\nu\), and of \(\rho\). Write \(s'=\xi-\rho\),
\(l=\theta+2\rho\), \(\kappa=\nu-s'\), \(r_0=7/64\) and
\(B_1=5\theta+4\rho+s'-1-m\).

\begin{table}[htbp]
\centering
\caption{Exponent bounds for the 26-group construction}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Exponent & Upper bound\\
\midrule
I diagonal & \((3\theta+s'-m)/2\) & \(-\tau_{26}/2\)\\
I Poisson zero & \((5\theta+2\rho+s'-3m)/4\)& \(-0.029\)\\
I regular (fourth power) & \(B_1\)& \(-0.033\)\\
I exceptional (fourth power)& \(B_1+2r_0(2s'+2\rho-(2-\alpha)l)\)& \(-0.0023\)\\
I spectral length & \(2\rho+s'+m-1-375l/512\)& \(-0.031\)\\
II natural diagonal & \(3\theta+\rho-s'/2+\nu-1/2\)& \(-0.00026\)\\
II natural spectral & \(5\theta/2+\rho/2+5\nu/4-1/2+r_0(\rho-\theta/2)\)& \(-0.009\)\\
II enlarged diagonal (square)& \(6\theta+2\kappa-\nu\)& \(-0.039\)\\
II enlarged spectral (square)& \(5\theta+\kappa+\nu/2-\rho+2r_0(\rho-\theta/2)\)& \(-0.057\)\\
II auxiliary lengths& \(4\theta-s',\quad4\theta+2\rho+\nu-1\)& \(-0.081,-0.015\)\\
\bottomrule
\end{tabular}
\end{table}

The companion calculation checks both this table and the classical
bounds of Section~\ref{sec:classical} in exact rational arithmetic. Run
\texttt{python3 anc/exponents.py} from the source directory. In
Type I, \(s_0=\sigma-3\theta-\tau_{26}\) and \(\sigma\le m\le\theta+\xi\).
The same vertices give \(Q\le R,\ Q^2R^2S'<x,\ Q^2S'<M_b\) and
\(Qx/(RS')<M_b^2\) with room for dyadic factors
(the \(Q^2S'\) condition has at least \(\tau_{26}\) in the exponent).
In Type II, \(1-3\sigma\le\nu\le1/4,\ s_0=\nu-\tau_{26}\),
\(s'>1/26,\ \nu>1/15\). In the spectral kernel
\(C/\sqrt U\) exceeds \(x^{0.24}\) and \(x^{0.20}\), respectively,
at the ideal lengths.

For use at a finite starting point we detail how the losses enter.
Use \(\mathfrak a,\mathfrak b\) from Section~\ref{sec:dispersion},
so \(\mathfrak b^{100}<\mathfrak a\). Strip the small common
factors before measuring the complete sums. Enumerating \(\ell,\Delta\),
allocations among the four factors, small labels, and the two residues
modulo \(\Delta\) costs less than \(\mathfrak b\) in total:
\(\Delta\le e^{4\vx^{1/16}}\), \(\ell\le F e^{2\vx^{11/24}}\),
and at fixed \(\Delta,\ell\) the count is at most
\((8k^2)^{\omega_0(\Delta\ell)}\Delta^2\).
Use \eqref{eq:point} and \(4k\vx^{11/24}<\vx^{7/12}\).
Any single divisor coefficient, root count or factorization multiplicity
in the subsequent sums costs at most \(\mathfrak b\).
With the small data fixed the lengths \(U,V,C,D\) in the spectral
kernel differ by factors at most \(\mathfrak b^4\) from their
ideal values in Section~\ref{sec:dispersion}.
The length \(P_0\) changes by at most \(\mathfrak b^{12}\).
On retained frequencies \(P\le10\mathfrak a^3\max(1,P_0)\).
In Type I with \(P_0\ge1\), the spectral length margin in the table gives
\(P\le L^{375/512}\). If \(P_0<1\), then \(P\le10\mathfrak a^3\).
Indeed \(\rho\ge\xi-s_0=0.2083+2\theta+(39/50)(\xi-l_0)\),
so \(L^{375/512}>x^{0.29}>10\mathfrak a^3\) even after the length
perturbations. For both types \(P,T\le\mathfrak a^5UV\), from
\(Q^2S'\le M_b\) in Type I and \(Q^2H_*\le S'\) in Type II.
Thus \(Y\ge10^7\) throughout.

For every \(P_0>0\) we have \(\sqrt P\min(1,(P_0/P)^2)\le\sqrt{P_0}\),
by splitting at \(P=P_0\).
In Type I the prefactor \(DU\sqrt{VP_0}\) changes by at most
\(\mathfrak b^{18}\), the spectral length factors by at most
\(2\mathfrak a^5\), and the argument of the exceptional power by
at most \(\mathfrak b^{28}\). The constant in \eqref{eq:spectrum},
dyadic summations, signs, logarithms and \(\sqrt{\max\tau(l)}\)
cost at most \(\mathfrak b^{10}\) using \eqref{eq:point}.
Thus the additional factor on the complete sum per unit norm is at most
\(\mathfrak a^7\); the Poisson zero obeys the same budget. Multiply
by the norm bound, including at most \(2\mathfrak b^{10}\mathfrak a^3\)
for the cutoff and coefficient losses, then by the first Cauchy
prefactor \(\mathfrak a^{30}\) and take the square root.
The resulting multiplier on an unsquared Type I bound is below
\(\mathfrak a^{30}\), including the small-divisor and dyadic sums.

In Type II fix a block \(T_0\le|t|\le2T_0\). Let \(C_-,C_+\) be the
extremes of \(C_0\) over the outer records. Before stripping common
factors their four moduli have product \(\Delta C_0\); hence, at fixed
\(\Delta\), \(C_+/C_-\le16\) in the original dyadic boxes.
Since \(\phi\) vanishes above 5, one may take
\(U_0=5M_f/(C_-S')\) in the Fourier integral. Its \(v'\)-density
is bounded uniformly by
\[
 10^7(16(10^{20}+1))^2\,\frac{M_fT_0}{C_-}
   (1+M_fT_0|v'|/C_+)^{-2}.
\]
This follows by scaling \(f\) and integrating by parts twice.
The \(v'\)-integral costs less than \(\mathfrak b\); the remaining
\(z\)-interval supplies the factor \(M_b/(Q^2R^2 S')\) up to
\(5B\Delta\) and dyadic constants. The interval kernel in \(\omega\)
is bounded by \(\min(16V+1,1/(2\|\omega\|))\), also of integral
less than \(\mathfrak b\). The class count contributes at most
\(\mathfrak b^4Q^4\), and the six other outer variables at most
\(\mathfrak b^6 Q^2R^2VK\). Together with the six outer coefficients,
two root labels, the Fourier normalizations and the small data, these
give the factor \(\mathfrak b^{100}\) on the squared prefactor used
in the text. The factor \(\mathfrak b^{40}\) on the squared norm
covers the representations of \(q_1nn'\), the divisors \(t\mid w\),
and the two short coefficients. The bound per unit norm loses at most
\(\mathfrak a^8\) as in Type I, using the fixed-level estimate.
Restoring \(H_*\), the extra cost on each unsquared relative bound
is less than \(\mathfrak a^{30}\).

Finally each length differs from its ideal block by at most
\(\mathfrak a^4\), including truncation at \(m=\theta+\xi\).
Every length monomial used above has total absolute degree below 30,
so this replacement costs at most \(\mathfrak a^{120}\).
The largest total multiplier on an unsquared bound is consequently
\(\mathfrak a^{150}\), and \(150\cdot10^{-18}<\tau_{26}/4\).
This retains a saving of at least \(x^{-\tau_{26}/4}\) at the tightest
endpoint. All tabulated entries for powers of a relative bound are
first converted back to the unsquared bound.

%% file: interval-spectrum.tex
\section{Effective constants for the classical estimate}\label{app:interval}
Here we use Selberg's bound \(0<r_f\le1/4\)
\cite[Theorem 4]{DI}. The first spectral column of the completed sum
is an interval indicator times \(h^{it}\). This permits the stronger
weight \(L^2/P\) of the interval-coefficient argument of
\cite[Theorem 7 and Section 8]{DI}. We give the constants since
the implicit constant in \eqref{eq:classical-K} affects \(M_{145}\).

\begin{lemma}\label{lem:interval-average}
Put \(d=10^{-15}\), \(C_d=2^{2^{10^{22}}}\).
For \(1\le P\le L\), uniformly over integer intervals \(I\subset[P,2P]\),
\[
 E_I(L,L^2/P)\le C_d L^{1+5d}P,\qquad
 E_I(L,Y)=\sum_{L\le l\le2L}\sum_{f\ {\rm exc}}Y^{2r_f}
                  \left|\sum_{n\in I}\rho_{f,\infty}(n)\right|^2 .
\]
\end{lemma}
\begin{proof}
Write \(E^*(L,Y)=\sup_I E_I(L,Y)\), \(\varepsilon=d/10\),
\(v=10^{-18}\). The initial estimate is
\begin{equation}\label{eq:class-initial}
 E^*(L,Y)\le A_\varepsilon(2LPY)^\varepsilon P(L+P+Y),
 \qquad A_\varepsilon=2^{2^{10^{20}}},\quad L,P,Y\ge1 .
\end{equation}
Use the nonnegative logarithmic test \(p(\log(1000Yy))\) in the
same-sign trace formula as in Appendix~\ref{app:spectral}. Its
exceptional transform has constant sign and magnitude \(\ge Y^{2r}/10\)
for \(0<r\le1/4\). Indeed, for \(|z|\le1/2\) real the power series
for \(J_z(y)=(y/2)^z(1+R_z)/\Gamma(1+z)\) gives
\(|R_z|\le y^2,\ |\partial_zR_z|\le2y^2\) on the support,
using \(\prod_{i=1}^j(i+z)\ge j!/2^j\).
There \(-\partial_z\log J_z(y)\ge\frac12\log(2/y)\),
\(J_{-2r}(y)\ge Y^{2r}/3\) and \(\log(2/y)>7\).
Insert these in \cite[(1.22)]{DI} and use
\((1-e^{-14r})/r\ge4(1-e^{-7/2})\).
The fixed-level regular spectra contribute at most a constant times
\((1+\log(2Y))P(L+P)\) by Appendix~\ref{app:spectral}.

On the geometric side let \(k'=lc\asymp PY\). Two partial summations
in \(m,n\) remove the test; its normalized first and mixed derivatives
are bounded by the first two derivatives of \(p\).
For \(K\le k'<2K\) choose inverse representatives \(a,b\) in
\((-k'/2,k'/2]\). An interval sum in each index is bounded by
\(\min(2P,2K/|a|)\) or \(\min(2P,2K/|b|)\). The pairs \(ab=1\)
cost at most \(4P^2\) per sign and modulus before the trace denominator.
For all other pairs \(k'\mid ab-1\). In a dyadic box
\(|a|\asymp A,\ |b|\asymp B\), the number of signed pairs is at
most \(16AB\), and their two interval sums cost at most
\(4K^2/(AB)\) per pair. Sum over divisors \(k'\) of \(ab-1\), then the
\(\tau(k')\) possible levels \(l\), and divide by \(k'\). The result,
including \(k'=1\), is bounded by a constant times
\((K+P^2)\max_{j\le 5K^2}\tau(j)\max_{j\le2K}\tau(j)(1+\log(2K))^2\).
Here \(K\le10^5PY\). Use
\(\tau(j)\le j^v(1-2^{-v})^{-2^{1/v}}\),
\(\|p^{(i)}\|_\infty\le50\cdot100^i\) for \(0\le i\le2\), and
\(\log t\le t^v/v\) for the dyadic sums. The constant including the
regular spectra is at most
\(\exp(10^9)(10^8/v)^{20}(2/v)^{2^{1/v+1}}<A_\varepsilon\).
This proves \eqref{eq:class-initial}.

For the recurrence put \(C_0=PY/L\ge1\). Exchanging the two factors
of the geometric modulus as in Lemma~\ref{lem:one-switch} gives
\[
 E^*(L,Y)\le C_1(1+\log(2Y))
 \left[(L+P+C_0)P+
       \max_{0\le i\le17}E^*(2^iC_0,Y)\right],\qquad C_1=\exp(10^9).
\]
In fact the new columns are \(n^{\pm it/2}1_I(n)\); Abel summation
in the weighted spectral norm bounds each by
\((1+|t|\log 2)\sup_{J\subset I}E_J^{1/2}\) on its block.
The level window \(w\) in Appendix~\ref{app:spectral} satisfies
\(\int|\widehat w(t)|(1+|t|)^8dt<10^{35}\) by its twelfth derivative
bound. This pays for both twists and the six derivatives of the
transformed test. For \(r\le1/4\) the opposite-sign transform is
bounded using \(K_{2r}(y)\ll(1+\log(2/y))(2/y)^{2r}\), by splitting
its integral at \(\log(2/y)\). The fixed-level strip probe still gives
\(A(r)\ge u_0^{-r}/250\). Including both regular spectral estimates
and all level blocks costs at most
\(2^{50}e^{600000+200}10^{16+35}<C_1\).

First set \(Y=L^{2-2d}/P\) and prove \(E^*(L,Y)\le C_d L^{1+4d}P\).
For \(L\le L_*=2^{10^{50}}\), \eqref{eq:class-initial} suffices since
\(10A_\varepsilon L_*^4<C_d/2\). For \(P\ge L^{1-2d}\) it also
suffices, since \(Y\le L\). Otherwise the new levels start at
\(L'=2^iL^{1-2d}\ge P\). For \(L>L_*\) they satisfy \(L'\le L/2\).
Applying the claimed bound there and raising its weight to \(Y\)
costs \((L/L')^{1-d}\), since \(2r_f\le1/2\). The recursive term
divided by the target is at most
\[
 C_1(1+3\log(2L))\,2^{85d}L^{-10d^2}<1/2.
\]
Its logarithm decreases for \(L\ge L_*\), and at \(L_*\) one has
\(\log L_*>10^{50}/2\). The additive term costs at most
\(10 C_1/d<C_d/2\) after division by \(L^{1+4d}P\).
Induction on dyadic ranges of \(L\) proves the claim. Raising the
weight by the final factor \(L^{2d}\) costs at most \(L^d\).
\end{proof}

\paragraph{Completion on the two rectangles.}
Use the completion of Appendix~\ref{app:spectral} with \(L=UV'\),
\(P_0=V'C/D'\), \(P\) the Poisson length, \(T\) the length of
\(|w|\), and \(Y=CV'\sqrt U/\sqrt{PT}\). At ideal lengths
\(T\le UV'\). In Type I,
\(\log_x(P_0/L)=2\rho+s+m-1-(\theta+2\rho)<-0.1\);
in Type II \(P_0=\sqrt L\). We retain \(P\le x^d\max(1,P_0)\).
For \(P_0<1\) in Type I this gives \(P\le x^d\), while
\(\rho\ge\xi-s_0\ge0.2083\) at ideal lengths. Thus \(P\le L\)
throughout, allowing the small length perturbations.
In both cases \(C/\sqrt U>x^{1/5}\) at the ideal lengths, so the
trace variable remains in the small-argument range \(Y>10^7\).
The fixed-level column contributes weight \(\max(1,L/T)^{r_f}\);
Lemma~\ref{lem:interval-average} gives \((L^2/P)^{r_f}\) to the
interval column. Its Mellin twist is removed by the same Abel
inequality. The remaining factor is at most
\(\max(1,C^2V'/L^2)^{1/4}\). Squaring the outside factor
\(D'U\sqrt{V'P_0}\) and inserting this gain gives the two monomials
\[
 CD'U^2(V')^2,\qquad C^2D'U(V')^{3/2},
\]
each bounded by \eqref{eq:classical-K}. The Ramanujan sum contributes
the \(D'^2W'U\) term with the logarithms given in
Appendix~\ref{app:spectral}.

For the absolute constant, take four derivatives in the first
Mellin variable and two in the second to integrate both the twist
and the transformed test. With six trace derivatives the total order
is at most twelve; fourteen integrations by parts in \(\widehat\phi\)
retain \(\min(1,(P_0/P)^2)\). For the omitted range use \(10^{20}\)
derivatives. The derivative factors are bounded by
\([10^4(10^{20}+1)]^{2\cdot10^{20}}\), of logarithm below \(10^{25}\).
Interval norms cost \(C_dL^{5d}\); level multiplicity and logarithms
are paid by the divisor estimate used in \eqref{eq:class-initial}
and by the explicit scale \eqref{eq:class-scale}.
On the rectangles, whose lengths are at most \(x^3\), the squared
bound is \(C_{\rm sp}x^{30d+10\cdot10^{-18}}\mathcal K^2\|B\|_2^2\);
here \(C_{\rm sp}>e^{10^{25}}(1+A_\varepsilon+C_d)^4\).
The corresponding quantitative rectangle estimate in the formalization is
\texttt{physical\_classical\_bound\_M0} in
\texttt{ClassicalDI/CorrectedBound/Closed.lean}.